\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{needspace,enumitem}
\usepackage{microtype}
\usepackage{xcolor,etoolbox}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\Hel}{Hel}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\cost}{cost}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\secref}[1]{\hyperref[#1]{Section~\ref*{#1}}}
\newcommand{\appref}[1]{\hyperref[#1]{Appendix~\ref*{#1}}}
\newcommand{\proofnote}{\nopagebreak[4]\noindent\ignorespaces}
\newcommand{\proofin}[3]{\hyperlink{proof:#1}{#2~\ref*{#3}}}
\newcommand{\proofstart}[1]{\hypertarget{proof:#1}{}}
\newcommand{\proofstep}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\aaV}{\mathbf A}
\newcommand{\bbV}{\mathbf B}
\newcommand{\vv}{\mathbf v}
\newcommand{\ww}{\mathbf w}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\F}{\mathsf F}
\newcommand{\Cstar}{\mathsf C^{*,\to}_{1/3}}
\newcommand{\Qcc}{\mathsf Q^{\leftrightarrow}_{1/3}}
\newcommand{\Rcc}{\mathsf R^{\leftrightarrow}_{1/3}}
\newcommand{\GG}{\mathcal G}
\newcommand{\SSS}{\mathcal S}
\newcommand{\II}{\mathcal I}
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\bs}{\mathbf s}
\newcommand{\bX}{\mathbf X}
\newcommand{\bY}{\mathbf Y}
\newcommand{\bZ}{\mathbf Z}
\newcommand{\Lab}{\mathsf L}
\newcommand{\Dy}{\mathsf Z}
\newcommand{\ppfun}{\mathsf p}
\newcommand{\lineof}{\mathsf{line}}
\newcommand{\labdist}{\mu}
\newcommand{\Avg}{\operatorname{Avg}}
\newcommand{\enc}{\mathsf{enc}}
\newcommand{\diff}{\mathsf D}
\newcommand{\readval}{\mathsf r}
\newcommand{\GF}{\mathbb F_{2^{2b}}}
\newcommand{\Id}{\mathbf I}

\hypersetup{linktoc=all,pdfauthor={Haoyu Wang and Pei Wu},pdftitle={Exponential Separation between Entanglement-Assisted One-Way and Unassisted Interactive Quantum Communication}}
\title{
Exponential Separation between Entanglement-Assisted\\
One-Way and Unassisted Interactive Quantum Communication}
\author{Haoyu Wang\\[-1pt]
  \normalsize Penn State University\\[-1pt]
  \small\texttt{hjw5492@psu.edu}
  \and
  Pei Wu\\[-1pt]
  \normalsize Penn State University\\[-1pt]
  \small\texttt{pei.wu@psu.edu}}
\date{}

\begin{document}
\maketitle
\vspace{-2.45em}
\begin{abstract}
For an arbitrarily small constant $0<\varepsilon<1/8$, we construct an explicit total Boolean function $\F_n:\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$. The entanglement-assisted one-way classical communication complexity of $\F_n$ is $\Theta(\log n)$. Every bounded-error interactive quantum protocol without prior entanglement requires $\Omega(n^{1/8-\varepsilon})$ qubits. A two-message public-coin classical protocol gives the matching upper bound $O(n^{1/8-\varepsilon})$.

Building on the shifted equality problem over finite groups studied by Anselm, Kundu, Lalonde, and Nayak (QIP 2027), we group shifts into queries so that equality holds at a nonzero shift in at most one query. This allows Bob to test all queries sequentially on a single quantum state that Alice prepares remotely using prior entanglement and \(O(\log n)\) classical bits. For the lower bound, we exploit the limited growth of Schmidt rank without prior entanglement to show, round by round, that a low-cost quantum protocol cannot reliably detect a match planted at a random query.
\footnote{\textbf{Note of this vesion.} 
  Through repeated discussions and extensive human steering with \mbox{GPT-6 Pro}, we obtained an exponential separation between entanglement-assisted one-way classical communication and unassisted interactive quantum communication, $O(\log^2 n)$~vs.~$\Omega(n^{1/10})$, around November 25, 2026.  On December 11, 2026, 
  \mbox{GPT-6.3 Astra} subsequently refined this result to give tight bounds in both sides, $\Theta(\log n)$~vs.~$\Theta(n^{1/8-\varepsilon})$.

  \smallskip
  Since the first exponential separation, we are working on a deeper understanding and clearer exposition of the proof.
  However, in light of the recent release of \mbox{GPT-6.3 Astra}, we decide to share this preliminary version now. The current version, prepared with assistance from \mbox{GPT-6.3 Astra}, \mbox{GPT-6.2 Sol}, and \mbox{GPT-6.1 Terra}, is only mathematically complete. We take full responsibility for its correctness. We plan to release a revised version soon with a detailed AI disclosure.}
\end{abstract}

\newpage
\begingroup
\small
\makeatletter
\patchcmd{\l@section}{1.0em}{0.20em}{}{}
\makeatother
\vspace{-0.35em}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:introduction}

Communication complexity studies the amount of communication needed to compute a function of inputs held by separate parties. In Yao's model~\cite{Yao79}, Alice receives $\mathbf x\in\{0,1\}^n$, Bob receives $\mathbf y\in\{0,1\}^n$, and they exchange messages so that Bob can output $\F(\mathbf x,\mathbf y)\in\{0,1\}$. Local computation is free, and the cost is the number of bits exchanged. A function is \emph{total} if it is defined on every input pair.

Quantum mechanics offers two ways to reduce this cost. The parties may send quantum messages~\cite{Yao93}, or they may share an entangled state before receiving their inputs~\cite{CB97}. These resources are closely related. Quantum teleportation~\cite{Teleport93} allows a qubit to be transmitted using two classical bits and prior entanglement. Yet the ability to send qubits does not give the parties a shared entangled state for free. How much can prior entanglement help when quantum communication is already allowed? This is a basic resource comparison in quantum communication complexity~\cite{BCMdW10}. We call a protocol \emph{unassisted} if the parties share no prior entanglement.

The number of messages is important here. In a one-way protocol, Alice must prepare her message without learning anything about Bob's input. If Bob can send information about his input first, Alice may be able to give a much shorter reply. A one-way lower bound may therefore disappear once Bob can speak. Anselm et al.~\cite[Theorem~1.1]{AKLN26} recently proved an $\Omega(n^{1/3})$ unassisted one-way quantum lower bound for a total Boolean function that has an $O(\log n)$-bit entanglement-assisted one-way classical protocol. Their function nevertheless admits an $O(\log n)$-bit classical interactive protocol~\cite[Theorems~4.3 and~5.1]{AKLN26}. They asked whether entanglement-assisted one-way classical communication can be exponentially more efficient than unassisted two-way quantum communication~\cite[Section~1.4]{AKLN26}.

We answer this question with an explicit total Boolean function whose entanglement-assisted one-way classical complexity is exponentially smaller than its unassisted interactive quantum complexity. The lower bound must use the absence of initial entanglement. The lower bounds of Linial and Shraibman~\cite{LS07}, for example, remain valid with prior entanglement. They therefore cannot give a large lower bound for a function with an efficient entanglement-assisted protocol.

We use public randomness throughout, represented by a string $\mathbf r$ independent of the inputs. Bob must output the function value with error at most $1/3$ on every input. For a protocol $\Pi$, write $\cost(\Pi)$ for the maximum communication over all inputs, random bits, and measurement outcomes, measured in bits for classical protocols and qubits for quantum protocols. Write $\Cstar(\F)$ for the minimum cost of an entanglement-assisted one-way classical protocol for $\F$. The parties may share any finite-dimensional state before receiving their inputs, and Alice sends Bob one message whose length depends only on $\mathbf r$.

Write $\Qcc(\F)$ and $\Rcc(\F)$ for the minimum costs of quantum and classical interactive protocols, respectively, computing $\F$ without prior entanglement. A sender may use local classical information, including measurement outcomes, to choose a positive message length and the next sender, or to terminate the protocol. Message lengths and these decisions are given to the receiver at no extra cost. A sender may also signal termination without sending data.

\begin{theorem}\label{thm:main}
For an arbitrarily small constant  $\varepsilon<1/8$, there is a family of total Boolean functions $\F_n:\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$ computable in deterministic polynomial time such that
\[
 \Cstar(\F_n)=\Theta(\log n),\qquad
 \Omega(n^{1/8-\varepsilon})\le\Qcc(\F_n)
 \le\Rcc(\F_n)\le O(n^{1/8-\varepsilon}).
\]
\end{theorem}
\proofnote \secref{sec:protocol} proves the entanglement-assisted one-way upper bound. \secref{sec:oneway-lower} proves the corresponding lower bound. \secref{sec:compare} proves the interactive quantum lower bound. \secref{sec:two-messages} gives a matching classical protocol that a quantum protocol can simulate with one qubit per bit. \secref{sec:function} defines $\F_n$ and \appref{sec:field} proves deterministic polynomial-time evaluation.

The lower bound allows both quantum communication and unrestricted interaction. A two-message classical protocol gives the matching upper bound. Thus both the assisted one-way cost and the unassisted interactive cost are determined up to constant factors.

\paragraph{Related work.}
Early separations between quantum and classical communication were obtained by Buhrman, Cleve, and Wigderson~\cite{BCW98} and Raz~\cite{Raz99}. Exponential one-way advantages were then obtained for relations, which allow several correct outputs, by Bar-Yossef, Jayram, and Kerenidis~\cite{BJK04}, and for partial Boolean functions by Gavinsky et al.~\cite{GKKRW07}. Gavinsky~\cite{Gav08} and Klartag and Regev~\cite{KR11} showed that a single quantum message can retain an exponential advantage against arbitrary classical interaction, for a relation and a partial Boolean function, respectively. For total Boolean functions, Anshu et al.~\cite{ABBD16} proved a superquadratic separation. Bansal and Sinha~\cite{BS21} and, independently, Sherstov, Storozhenko, and Wu~\cite{SSW23} obtained a nearly cubic separation. Hasegawa and Le Gall~\cite{HL26} obtained a polynomial separation with a constant number of quantum messages. Gavinsky~\cite{Gav26} obtained an exponential separation using only two quantum messages, subsequently strengthened by Le Gall~\cite{LG26}. Gavinsky~\cite{Gav26b} also proved a polynomial separation in the one-way model.

For the comparison with and without prior entanglement, Gavinsky, Kempe, Regev, and de Wolf~\cite{GKRW06} proved an exponential separation for a relation in the simultaneous-message model, where both parties send a message to a referee. Arunachalam and Girish~\cite{AG23} obtained such a separation for a partial Boolean function in that model. Hasegawa, Le Gall, and Modanese~\cite{HLM25} proved an arbitrary-round unassisted quantum lower bound for a relation requiring outputs at both parties, despite a zero-communication entangled strategy. Anselm et al.~\cite{AKLN26} showed that prior entanglement can reduce one-way communication exponentially for a total Boolean function. In their shifted equality problem, Bob specifies a single shift that pairs the entries of Alice's two tables.

\subsection{Notation}\label{sec:notation}

\paragraph{Probability and fields.}
All logarithms are to base $2$, except that $\ln$ is the natural logarithm. We write $\Pr$ and $\E$ for probability and expectation, with subscripts specifying the distribution or variables. Thus $\E_{\mathbf r}$ averages over the public random string. For an event $E$, its indicator $\ind[E]$ is $1$ when $E$ holds and $0$ otherwise. For a prime power $q$, write $\mathbb F_q$ for the field with $q$ elements. For binary vectors of the same length, $\mathbf u\cdot\mathbf v$ is their inner product over $\mathbb F_2$.

\paragraph{Matrices.}
Write $\Id_d$ for the $d\times d$ identity, and $\Id$ when its size is clear. For a matrix $\mathbf M$, let $\mathbf M^{\mathsf T}$ and $\mathbf M^\dagger$ be its transpose and conjugate transpose. We use $\Tr$ and $\rank$ for trace and rank. For Hermitian matrices, $\mathbf M\preceq\mathbf N$ means that $\mathbf N-\mathbf M$ is positive semidefinite. Write $\norm{\mathbf M}$ for the operator norm, $\norm{\mathbf M}_1=\Tr\sqrt{\mathbf M^\dagger\mathbf M}$ for the trace norm, and $\norm{\cdot}_2$ for the Euclidean norm.

\paragraph{Quantum states.}
For a fixed orthonormal basis, $\ket{i}$ denotes its $i$th vector. A qubit has computational basis $\{\ket{0},\ket{1}\}$. The Schmidt rank of a bipartite pure state is the number of nonzero terms in its Schmidt decomposition. For density matrices $\mathbf R,\mathbf S$ on the same space, define their root fidelity as $\norm{\sqrt{\mathbf R}\sqrt{\mathbf S}}_1$, their trace distance as $\tfrac12\norm{\mathbf R-\mathbf S}_1$, and their Hellinger distance as $\Hel(\mathbf R,\mathbf S)=\sqrt{1-\norm{\sqrt{\mathbf R}\sqrt{\mathbf S}}_1}$.

\section{Function Construction}\label{sec:function}

In this section, we construct $\F_n$ from shifted equality tests on matrix tables.

\paragraph{Shifted equality.}
The function $\mathsf{ShiftEq}$ of Anselm et al.~\cite[Definition~5.1]{AKLN26} compares tables on a finite vector space. Let $\SSS$ be a finite vector space over $\mathbb F_2$, with zero $\mathbf0$, and let $\GG$ be a finite group. Alice receives tables $\mathbf C_1,\mathbf C_2:\SSS\to\GG$. Bob receives a table $\mathbf C:\SSS\to\GG$ and a shift $\vv\in\SSS$. Define $\mathsf{ShiftEq}$ to be $1$ exactly when
\[
 \mathbf C_1(\ww)\mathbf C_2(\ww+\vv)=\mathbf C(\ww)
 \qquad\text{for every }\ww\in\SSS.
\]

\paragraph{Construction idea.}
Take $\mathbf C_2(\ww)=\mathbf C_1(\ww)^{-1}$ to obtain the difference table for a single shift. In our construction, shifts are grouped into subspaces whose pairwise intersections are $\{\mathbf0\}$. Each subspace defines one query. The query matches when the two parties' difference tables agree for all shifts in the subspace. Bob modifies his entry at zero to include the query index. Two nonzero agreeing shifts from distinct queries would give two expressions for the same difference and force their indices to agree. This bounds the total error when Bob tests all queries on one quantum state.

One difference at each query also defines a line in a three-dimensional space over a finite field. Bob's modification makes all of his lines pass through a point determined by his input. Define the function to be $1$ when Alice's lines are pairwise disjoint and some query matches. Matching labels give the same line. Thus, after receiving Bob's point, Alice has at most one possible matching query.

\subsection{Parameters and Input Space}\label{sec:parameters}

Fix a constant $0<\varepsilon<1/8$. The parameter $m$ will be the number of bits in each coordinate of Bob's point. Let $a$ be the least positive integer such that $(8+6/a+1/a^2)^{-1}\ge1/8-\varepsilon$. For each positive integer $k$, define
\begin{equation}\label{eq:size-group}
 m=2^{a^2k},\qquad e=\log m+ak,\qquad l=1+3\cdot2^e,\qquad b=m^2 2^e.
\end{equation}

\paragraph{Indices and positions.}
Let $T$ be an indeterminate. For a positive integer $i$, write $\mathcal P_i$ for the space of polynomials over $\mathbb F_2$ of degree less than $i$, including zero. Polynomials are written in bold and identified with their coefficient vectors. Thus $\mathbf u=\sum_{h=0}^{i-1}u_hT^h$ is encoded by $(u_0,\ldots,u_{i-1})\in\mathbb F_2^i$. Encode a tuple by concatenating these coefficient strings. The query indices and table positions are
\[
 \II=\mathcal P_{ak}^{\,3a},\qquad
 \SSS=\mathcal P_k\times\mathcal P_{(a+1)k-1}^{\,3a}.
\]
These spaces have sizes $|\II|=m^3$ and $|\SSS|=2^{k+3a((a+1)k-1)}$. An index has $3\log m$ bits. Order both spaces lexicographically by their encodings.

Each table position will hold an $l\times l$ matrix with $2b$ bits per entry. Given the input length $n$, take the largest positive integer $k$ such that
\begin{equation}\label{eq:length}
 2bl^2|\SSS|\le n,\qquad m\le n^{1/8-\varepsilon}.
\end{equation}
If no such $k$ exists, set $\F_n\equiv0$. Otherwise, fix these parameters throughout. All implicit constants may depend on $\varepsilon$.

\paragraph{Fields and encodings.}
Set $\KK=\mathbb F_{2^m}$. For a field $\mathbb F$ and a positive integer $d$, write $\operatorname{SL}_d(\mathbb F)$ for the group of $d\times d$ matrices over $\mathbb F$ with determinant $1$. We use points in $\KK^3$ and tables with entries in $\GG=\operatorname{SL}_l(\GF)$.
\appref{sec:field} constructs binary linear bijections from $\KK$ and $\GF$ to strings of $m$ and $2b$ bits, respectively. Field addition corresponds to bitwise XOR. Write $\enc$ for these encodings and $\Vert$ for concatenation. Encode tuples in order and matrices row by row. For a binary string $\mathbf z$ of length at least $i$, write $\mathbf z_{[i]}$ for its first $i$ bits. Write $\mathbf0_d$ for the all-zero string of length $d$.

A table $\mathbf C\in\GG^\SSS$ assigns a matrix to each position in $\SSS$. Products and inverses of tables are taken at each position.

\subsection{Shifts, Differences, and Lines}\label{sec:labels}

Each query compares a tuple of difference tables, which we call its label. One entry of the label determines a line.

For $\bs=(\mathbf s_1,\ldots,\mathbf s_{3a})\in\II$ and $\mathbf u\in\mathcal P_k$, let $\bs\mathbf u=(\mathbf s_1\mathbf u,\ldots,\mathbf s_{3a}\mathbf u)$, where multiplication is in $\mathbb F_2[T]$. Each nonzero product has degree at most $(a+1)k-2$. The shifts at query $\bs$ form the subspace
\begin{equation}\label{eq:space}
 \LL_{\bs}=\{(\mathbf u,\bs\mathbf u):\mathbf u\in\mathcal P_k\}\subseteq\SSS,\qquad
 \vv_{\bs}=(1,\bs).
\end{equation}
Here $\vv_{\bs}$ is the shift obtained from the constant polynomial $1$. Since the first coordinate determines $\mathbf u$, we have $|\LL_{\bs}|=2^k$. If a shift belongs to both $\LL_{\bs}$ and $\LL_{\bs'}$ for distinct indices $\bs,\bs'\in\II$, then $\bs\mathbf u=\bs'\mathbf u$. A component where the indices differ forces $\mathbf u=0$, since $\mathbb F_2[T]$ has no zero divisors. Therefore $\LL_{\bs}\cap\LL_{\bs'}=\{\mathbf0\}$.

\begin{definition}[Differences and labels]\label{def:label}
For a table $\mathbf C\in\GG^\SSS$, shift $\vv\in\SSS$, and query index $\bs\in\II$, define the difference table $\diff_{\vv}(\mathbf C)\in\GG^\SSS$ and the label $\Dy_{\bs}(\mathbf C)$ by
\[
 \diff_{\vv}(\mathbf C)(\ww)=\mathbf C(\ww)\mathbf C(\ww+\vv)^{-1}
 \quad(\ww\in\SSS),\qquad
 \Dy_{\bs}(\mathbf C)=\bigl(\diff_{\vv}(\mathbf C)\bigr)_{\vv\in\LL_{\bs}}.
\]
\end{definition}

For a label $\bZ$ at index $\bs$, let $\bZ_{\vv}(\ww)$ be its matrix at shift $\vv\in\LL_{\bs}$ and position $\ww\in\SSS$. We read a field element from a matrix as follows. For $\mathbf G=(g_{ij})\in\GG$, take the least column index $j$ with $g_{2j}\ne0$ and define $\readval(\mathbf G)=g_{1j}/g_{2j}$. Such a column exists because $\mathbf G$ is invertible. Let $\mathbf E_{12}$ be the matrix with a $1$ in position $(1,2)$ and zeros elsewhere. For $\delta\in\GF$, define $\mathbf H(\delta)=\Id+\delta\mathbf E_{12}$. This matrix has determinant $1$, and left multiplication by it gives
\begin{equation}\label{eq:read}
 \readval(\mathbf H(\delta)\mathbf G)
 =\frac{g_{1j}+\delta g_{2j}}{g_{2j}}=\readval(\mathbf G)+\delta.
\end{equation}

The parameters satisfy $2b\ge4m+3\log m$. We use the first $4m$ bits of a field element to encode a direction and an intercept in $\KK^2$.

\begin{definition}[Line of a label]\label{def:line}
For a label $\bZ$ at index $\bs$, define its direction $\mathsf d(\bZ)$ and intercept $\mathsf h(\bZ)$ in $\KK^2$ by
\[
 \enc(\mathsf d(\bZ))\Vert\enc(\mathsf h(\bZ))
 =\enc\bigl(\readval(\bZ_{\vv_{\bs}}(\mathbf0))\bigr)_{[4m]}.
\]
The line of $\bZ$ in $\KK^3$ is
\begin{equation}\label{eq:line}
 \lineof(\bZ)=\{(\mathsf h(\bZ)+r\mathsf d(\bZ),r):r\in\KK\}.
\end{equation}
\end{definition}

\subsection{Function Construction}\label{sec:definition}

For each query, Bob changes his table at zero so that the resulting line passes through a point determined by his input. The function compares Alice's label with this modified label.

\paragraph{Input tables.}
Read the first $2bl^2|\SSS|$ bits of each input as $|\SSS|$ matrices over $\GF$, ordered by their positions in $\SSS$. Replace each matrix whose determinant is not $1$ by $\Id$, and ignore the remaining input bits. Let $\aaV$ and $\bbV$ be the tables obtained from Alice's input $\mathbf x$ and Bob's input $\mathbf y$, respectively.

\paragraph{Alice's labels.}
Alice's label at query $\bs\in\II$ is $\Dy_{\bs}(\aaV)$. Define the set of tables with two intersecting query lines by
\[
 \mathcal E=\{\aaV\in\GG^\SSS:\exists\,\bs\ne\bs'\text{ in }\II,\ 
 \lineof(\Dy_{\bs}(\aaV))\cap\lineof(\Dy_{\bs'}(\aaV))\ne\varnothing\}.
\]

\paragraph{Bob's labels.}
Decode the first $3m$ bits of $\enc(\readval(\bbV(\mathbf0)))$ as a point $\ppfun(\bbV)=(p_1,p_2,p_3)\in\KK^3$. For $\bs\in\II$, let $\bZ=\Dy_{\bs}(\bbV)$. The line $\lineof(\bZ)$ passes through this point if its intercept is $(p_1,p_2)+p_3\mathsf d(\bZ)$. We change the intercept accordingly and store the query index in the remaining bits. Define $\delta_{\bs}\in\GF$ by
\begin{equation}\label{eq:modify}
 \enc(\delta_{\bs})=
 \mathbf0_{2m}\Vert\enc(\mathsf h(\bZ)+(p_1,p_2)+p_3\mathsf d(\bZ))
 \Vert\enc(\bs)\Vert \mathbf0_{2b-4m-3\log m}.
\end{equation}
Let $\bbV_{\bs}$ agree with $\bbV$ off $\mathbf0$ and set
\[
 \bbV_{\bs}(\mathbf0)=\mathbf H(\delta_{\bs})\bbV(\mathbf0),\qquad
 \Dy'_{\bs}(\bbV)=\Dy_{\bs}(\bbV_{\bs}).
\]
Since $\vv_{\bs}\ne\mathbf0$, this modification sends $\bZ_{\vv_{\bs}}(\mathbf0)$ to $\mathbf H(\delta_{\bs})\bZ_{\vv_{\bs}}(\mathbf0)$. The reading identity \eqref{eq:read} and the encoding of $\delta_{\bs}$ give, for $\bZ'=\Dy'_{\bs}(\bbV)$,
\begin{equation}\label{eq:incidence}
 \mathsf d(\bZ')=\mathsf d(\bZ),\qquad
 \mathsf h(\bZ')=(p_1,p_2)+p_3\mathsf d(\bZ),\qquad
 \ppfun(\bbV)\in\lineof(\bZ').
\end{equation}
The last relation follows by taking $r=p_3$ in the line equation.

A query $\bs$ \emph{matches} if $\Dy_{\bs}(\aaV)=\Dy'_{\bs}(\bbV)$.

\begin{definition}[The function]\label{def:main}
For $\aaV,\bbV\in\GG^\SSS$, define
\begin{equation}\label{eq:function}
 \F(\aaV,\bbV)=1
 \quad\Longleftrightarrow\quad
 \aaV\notin\mathcal E
 \ \text{ and }\ 
 \Dy_{\bs}(\aaV)=\Dy'_{\bs}(\bbV)\text{ for some }\bs\in\II.
\end{equation}
For binary inputs, set $\F_n(\mathbf x,\mathbf y)=\F(\aaV,\bbV)$ using the decoded tables.
\end{definition}

The following lemma relates the coordinate length $m$ to the input length $n$.

\begin{lemma}[Parameter choice]\label{lem:scale}
We have $m=\Theta(n^{1/8-\varepsilon})$, and $\F_n$ is computable in deterministic polynomial time.
\end{lemma}
\proofnote We prove this lemma in \proofin{scale}{Appendix}{sec:field}.

\Needspace{10\baselineskip}
\section{Entanglement-Assisted One-Way Classical Upper Bound}\label{sec:protocol}

In this section, we prove the $O(\log n)$ entanglement-assisted one-way upper bound. Alice prepares Bob's state using their shared entanglement, and Bob tests the queries in order on that state.

\begin{theorem}\label{thm:upper}
The function $\F_n$ satisfies $\Cstar(\F_n)=O(\log n)$.
\end{theorem}
\proofnote We prove this theorem after stating the next two lemmas.

Fix the input tables $\aaV,\bbV$. For each $\bs\in\II$, let
\[
 \mathcal T_{\bs}=\{\vv\in\LL_{\bs}:\diff_{\vv}(\aaV)=\diff_{\vv}(\bbV_{\bs})\}.
\]
Query $\bs$ matches exactly when $\mathcal T_{\bs}=\LL_{\bs}$. The query index stored in Bob's modification ensures that at most one of these sets contains a nonzero shift.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:shifts}
Each $\mathcal T_{\bs}$ is a subspace of $\LL_{\bs}$. At most one $\mathcal T_{\bs}$ contains a nonzero shift.
\end{lemma}
\proofnote The proof appears near the end of \proofin{shifts}{Section}{sec:protocol}.

\Needspace{9\baselineskip}
The next lemma gives the projections used to prepare and test Bob's state.

\begin{lemma}\label{lem:projections}
There is a Hilbert space $\mathcal V$ of dimension $d=|\SSS|\,|\GG^\SSS|$ and orthogonal projections $\mathbf P=\mathbf P(\aaV)$ and $\mathbf Q_{\bs}=\mathbf Q_{\bs}(\bbV)$ such that for every pair of input tables and every $\bs\in\II$,
\begin{equation}\label{eq:rate}
 \rank\mathbf P=d/|\SSS|,\qquad
 \frac{\Tr(\mathbf P\mathbf Q_{\bs})}{\rank\mathbf P}
 =\frac{|\mathcal T_{\bs}|}{2^k}.
\end{equation}
\end{lemma}
\proofnote We prove this lemma at the end of \proofin{projections}{Section}{sec:protocol}.

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Let $\mathbf R=\mathbf P/\rank\mathbf P$ for the projections in Lemma~\ref{lem:projections}. Testing $\mathbf Q_{\bs}$ on $\mathbf R$ accepts with probability $|\mathcal T_{\bs}|/2^k$. We use a constant number of tensor factors to make the sum of the error probabilities small, using the bound on nonzero agreeing shifts in Lemma~\ref{lem:shifts}.

\proofstep{Protocol.}
Set $r=3a^2+5$ and $w=\lceil|\SSS|^r\ln100\rceil$. Fix an orthonormal basis of $\mathcal V$ and let $\ket{1},\ldots,\ket{d^r}$ be the induced basis of $\mathcal V^{\otimes r}$. Alice and Bob share $w$ independent copies of $\ket{\Phi}=d^{-r/2}\sum_{i=1}^{d^r}\ket i\ket i$, with one half each. Alice's message is an index in $\{0,\ldots,w\}$.
\begin{enumerate}
 \item If $\aaV\in\mathcal E$, Alice sends index $0$. Otherwise, she measures her halves in order with projections $(\mathbf P^{\otimes r})^{\mathsf T}$ and $\Id-(\mathbf P^{\otimes r})^{\mathsf T}$, with the transpose taken in the chosen basis. She sends the index of the first copy with the first outcome. If every copy gives the second outcome, she sends index $0$.
 \item If Alice sends index $0$, Bob outputs $0$. Otherwise, on his half of the indicated copy, he measures $\{\mathbf Q_{\bs}^{\otimes r},\Id-\mathbf Q_{\bs}^{\otimes r}\}$ for each $\bs\in\II$ in lexicographic order. He outputs $1$ if any measurement gives the first outcome, and $0$ otherwise.
\end{enumerate}

\proofstep{State preparation.}
The identity $(\mathbf M^{\mathsf T}\otimes\Id)\ket{\Phi}=(\Id\otimes\mathbf M)\ket{\Phi}$ holds for every matrix $\mathbf M$ on $\mathcal V^{\otimes r}$. Thus, conditioned on the first outcome at one copy, Bob has state $\mathbf R^{\otimes r}$, and this outcome has probability $\Tr(d^{-r}\mathbf P^{\otimes r})=|\SSS|^{-r}$. The copies are independent, so Bob has the same conditional state at the first successful copy. The probability that all copies fail is at most
$(1-|\SSS|^{-r})^w\le\exp(-w/|\SSS|^r)\le1/100$.

\proofstep{Error and cost.}
The answer is correct whenever $\aaV\in\mathcal E$. Suppose $\aaV\notin\mathcal E$ and the state preparation succeeds. A matching query accepts with probability $1$ when tested on $\mathbf R^{\otimes r}$. By \eqref{eq:rate}, a nonmatching query accepts with probability at most $2^{-r}$. Lemma~\ref{lem:shifts} shows that at most one query needs this bound. Every other nonmatching query has $\mathcal T_{\bs}=\{\mathbf0\}$ and accepts with probability $2^{-kr}$. Gao's quantum union bound~\cite[Theorem~1(b)]{Gao15} bounds the error of the sequential tests by four times the sum of these probabilities. Since $m^3=2^{3a^2k}$,
\[
 \Pr[\text{error}]\le\tfrac1{100}+4(2^{-r}+m^3\,2^{-kr})
 \le\tfrac1{100}+4(2^{-5}+2^{-5k})<\tfrac13 .
\]
Alice's index has $\lceil\log(w+1)\rceil=O(r\log|\SSS|)=O(\log n)$ bits.
\end{proof}

\paragraph{Proofs of the two lemmas.}
Write $\mathbf W(\cdot+\vv)$ for the table whose entry at $\ww$ is $\mathbf W(\ww+\vv)$. For every table $\mathbf W$ and shifts $\vv,\vv'\in\SSS$, we have
\begin{equation}\label{eq:chain}
 \diff_{\vv}(\mathbf W)\,\diff_{\vv'}(\mathbf W)(\cdot+\vv)
 =\diff_{\vv+\vv'}(\mathbf W).
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:shifts}]\proofstart{shifts}
For each $\bs\in\II$, the zero shift belongs to $\mathcal T_{\bs}$. The identity \eqref{eq:chain} makes $\mathcal T_{\bs}$ closed under addition. Hence it is a subspace over $\mathbb F_2$.

Suppose distinct indices $\bs,\bs'\in\II$ have nonzero shifts $\vv\in\mathcal T_{\bs}$ and $\vv'\in\mathcal T_{\bs'}$. Their shift subspaces meet only at zero, so $\mathbf0,\vv,\vv',\vv+\vv'$ are distinct. The tables $\bbV,\bbV_{\bs},\bbV_{\bs'}$ agree away from zero. Applying \eqref{eq:chain} in the two orders gives
\[
 \begin{aligned}
 \diff_{\vv+\vv'}(\aaV)(\mathbf0)
 &=\diff_{\vv}(\bbV_{\bs})(\mathbf0)\diff_{\vv'}(\bbV_{\bs'})(\vv)
 =\mathbf H(\delta_{\bs})\diff_{\vv+\vv'}(\bbV)(\mathbf0),\\
 \diff_{\vv+\vv'}(\aaV)(\mathbf0)
 &=\diff_{\vv'}(\bbV_{\bs'})(\mathbf0)\diff_{\vv}(\bbV_{\bs})(\vv')
 =\mathbf H(\delta_{\bs'})\diff_{\vv+\vv'}(\bbV)(\mathbf0).
 \end{aligned}
\]
Cancel the common invertible right factor and compare the $(1,2)$ entries to obtain $\delta_{\bs}=\delta_{\bs'}$. Their encodings contain the distinct query indices, a contradiction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:projections}]\proofstart{projections}
Let $\mathcal V$ have orthonormal basis $\{\ket{\ww,\mathbf C}:\ww\in\SSS,\ \mathbf C\in\GG^\SSS\}$. For $\mathbf W\in\GG^\SSS$, define
\[
 \ket{\psi_{\mathbf W}}=\frac1{\sqrt{|\SSS|}}\sum_{\ww\in\SSS}
 \ket{\ww,\mathbf W\,\aaV(\cdot+\ww)^{-1}},\qquad
 \mathbf P=\sum_{\mathbf W\in\GG^\SSS}\ket{\psi_{\mathbf W}}\bra{\psi_{\mathbf W}}.
\]
For each position $\ww$, right multiplication by $\aaV(\cdot+\ww)^{-1}$ permutes the tables. Thus the vectors $\ket{\psi_{\mathbf W}}$ are orthonormal, and $\mathbf P$ is an orthogonal projection of rank $|\GG^\SSS|=d/|\SSS|$. It depends only on $\aaV$.

For $\bs\in\II$ and $\vv\in\LL_{\bs}$, define the unitary
\[
 \mathbf U_{\bs,\vv}\ket{\ww,\mathbf C}
 =\ket{\ww+\vv,\mathbf C\,\diff_{\vv}(\bbV_{\bs})(\cdot+\ww)}.
\]
This operator permutes the basis and depends only on Bob's input. By \eqref{eq:chain}, for $\vv,\vv'\in\LL_{\bs}$ we have $\mathbf U_{\bs,\vv'}\mathbf U_{\bs,\vv}=\mathbf U_{\bs,\vv+\vv'}$ and $\mathbf U_{\bs,\mathbf0}=\Id$. Therefore $\mathbf U_{\bs,\vv}^\dagger=\mathbf U_{\bs,-\vv}$, and
\[
 \mathbf Q_{\bs}=2^{-k}\sum_{\vv\in\LL_{\bs}}\mathbf U_{\bs,\vv},
 \qquad \mathbf Q_{\bs}^\dagger=\mathbf Q_{\bs}=\mathbf Q_{\bs}^2.
\]
Hence $\mathbf Q_{\bs}$ is an orthogonal projection.
To compute the overlap, compare the basis labels of $\mathbf U_{\bs,\vv}\ket{\psi_{\mathbf W}}$ and $\ket{\psi_{\mathbf W}}$ at position $\ww+\vv$. They agree exactly when
\[
 \mathbf W\,\aaV(\cdot+\ww)^{-1}\diff_{\vv}(\bbV_{\bs})(\cdot+\ww)
 =\mathbf W\,\aaV(\cdot+\ww+\vv)^{-1}.
\]
Cancel $\mathbf W$, multiply on the left by $\aaV(\cdot+\ww)$, and translate back by $\ww$. The resulting condition is $\diff_{\vv}(\bbV_{\bs})=\diff_{\vv}(\aaV)$, independent of $\ww$. Thus $\bra{\psi_{\mathbf W}}\mathbf U_{\bs,\vv}\ket{\psi_{\mathbf W}}=\ind[\vv\in\mathcal T_{\bs}]$. Averaging over independent uniform $\mathbf W\in\GG^\SSS$ and $\vv\in\LL_{\bs}$ gives
\[
 \frac{\Tr(\mathbf P\mathbf Q_{\bs})}{\rank\mathbf P}
 =\E_{\mathbf W,\vv}\bra{\psi_{\mathbf W}}\mathbf U_{\bs,\vv}\ket{\psi_{\mathbf W}}
 =|\mathcal T_{\bs}|/2^k.\qedhere
\]
\end{proof}

The initial entanglement in this protocol has large Schmidt rank. The lower bound in the next section starts from Schmidt rank one and bounds its growth under communication.

\Needspace{10\baselineskip}
\section{Unassisted Interactive Quantum Lower Bound}\label{sec:lower}

In this section, we prove an $\Omega(m)$ lower bound for unassisted quantum communication, where $m$ is the number of bits in each coordinate of Bob's point. We compare independent uniform tables with tables conditioned to match at a uniformly chosen query.

\begin{theorem}\label{thm:quantum-lower}
The function $\F_n$ satisfies $\Qcc(\F_n)=\Omega(n^{1/8-\varepsilon})$.
\end{theorem}
\proofnote We prove this theorem in \proofin{quantum-lower}{Section}{sec:compare}.

The following simulation reduces the lower bound to protocols with a fixed sender and message length in each round.

\begin{lemma}\label{lem:dynamic-schedule}
For every integer $q\ge0$, an unassisted quantum protocol of cost at most $q$ qubits can be simulated by an unassisted protocol with $2(q+1)$ alternating four-qubit messages, starting with Alice, and the same output distribution on every input.
\end{lemma}
\proofnote The proof appears in \proofin{dynamic-schedule}{Appendix}{sec:dynamic-schedule}.

\secref{sec:point} gives two distributions that a correct protocol must distinguish. \secref{sec:states} bounds its distinguishing advantage by the change in the receiver's state after each message.

\Needspace{12\baselineskip}
\subsection{Two Input Distributions}\label{sec:point}

In this subsection, we construct two input distributions with uniform marginals. First draw $\bX,\bY$ independently and uniformly from $\GG^\SSS$, and denote their joint distribution by $\lambda_0$. For each query index $\bs\in\II$, let $\labdist_{\bs}$ be the distribution of Alice's label $\Dy_{\bs}(\bX)$. Write $\mathbf p=\ppfun(\bY)$ for the point determined by Bob's table. The next lemma shows that Bob's modified label has the same distribution as Alice's label.

\begin{lemma}\label{lem:labels}
For $(\bX,\bY)\sim\lambda_0$, the following hold.
\begin{enumerate}
 \item $\Pr[\bX\in\mathcal E]\le\binom{m^3}{2}2^{-m}$.
 \item The point $\mathbf p$ is uniform on $\KK^3$ and independent of $(\Dy_{\bs}(\bY))_{\bs\in\II}$.
 \item For each $\bs\in\II$, the modified label $\Dy'_{\bs}(\bY)$ has distribution $\labdist_{\bs}$. Conditional on $\Dy'_{\bs}(\bY)=\bZ$ for any $\bZ$ with $\labdist_{\bs}(\bZ)>0$, the point $\mathbf p$ is uniform on $\lineof(\bZ)$.
\end{enumerate}
\end{lemma}
\proofnote We prove this lemma in \proofin{labels}{Appendix}{sec:geometry}.

Fix $\bs\in\II$. By Lemma~\ref{lem:labels}(3), both parties' labels have distribution $\labdist_{\bs}$. Draw a label $\bZ\sim\labdist_{\bs}$, then draw the tables independently from their conditional distributions
\[
 \lambda_0(\bX\mid\Dy_{\bs}(\bX)=\bZ)
 \quad\text{and}\quad
 \lambda_0(\bY\mid\Dy'_{\bs}(\bY)=\bZ).
\]
Denote the resulting distribution by $\lambda_{1,\bs}$. Choosing $\bs$ uniformly from $\II$ gives $\lambda_1=m^{-3}\sum_{\bs\in\II}\lambda_{1,\bs}$.

\begin{lemma}\label{lem:gap}
For every $\bs\in\II$, both marginals of $\lambda_{1,\bs}$ are uniform. Moreover,
\begin{equation}\label{eq:gap}
 \Pr_{\lambda_0}[\F(\bX,\bY)=1]\le m^3 2^{-2b}=o(1),\qquad
 \Pr_{\lambda_1}[\F(\bX,\bY)=0]\le\binom{m^3}{2}2^{-m}=o(1).
\end{equation}
\end{lemma}
\proofnote We prove this lemma at the start of \proofin{gap}{Section}{sec:aux-proofs}.

It follows from \eqref{eq:gap} that a protocol with error at most $1/3$ accepts with probability at least $2/3-o(1)$ under $\lambda_1$ and at most $1/3+o(1)$ under $\lambda_0$.

\subsection{Conditioning on a Query Label}\label{sec:states}

In this subsection, we compare the receiver's state before and after conditioning the sender's input on a label. We first bound this change for any low-dimensional encoding of the sender's table.

Let $\mathbf C$ be uniform on $\GG^\SSS$. For each $\bs\in\II$, set $\Lab_{\bs}=\Dy_{\bs}$ when encoding Alice's table and $\Lab_{\bs}=\Dy'_{\bs}$ when encoding Bob's table. An average over $(\bs,\bZ)$ means that $\bs$ is uniform on $\II$ and, conditional on $\bs$, the label $\bZ$ has distribution $\labdist_{\bs}$.

\begin{lemma}\label{lem:states}
There is a constant $c>0$ such that, for either choice of the label maps and every integer $0\le q\le cm$, every encoding $\mathbf C\mapsto\mathbf R_{\mathbf C}$ into $2^q$-dimensional density matrices satisfies
\begin{equation}\label{eq:states}
 \E_{\bs,\bZ}\Hel\!\left(
 \E[\mathbf R_{\mathbf C}\mid\Lab_{\bs}(\mathbf C)=\bZ],
 \E_{\mathbf C}\mathbf R_{\mathbf C}\right)^2
 =O(m^{-2}).
\end{equation}
\end{lemma}
\proofnote We prove this lemma in \proofin{states}{Appendix}{sec:both-encodings} using the product estimate proved in \appref{sec:product}.

We apply this encoding bound to the receiver's state after each message.

\paragraph{The receiver's state.}
Let $\Pi$ use an even number $r\ge2$ of alternating four-qubit messages, starting with Alice, as in Lemma~\ref{lem:dynamic-schedule}. For a distribution $\lambda$ on pairs of tables, $\Pr_\lambda[\Pi=1]$ is the probability that Bob outputs $1$, averaged over both the inputs and the public random string $\mathbf r$. Fix $\mathbf r$ and denote the resulting protocol by $\Pi_{\mathbf r}$. Each party uses the $n$-bit encoding of its table. Purify the local operations by storing measurement outcomes coherently and deferring the measurements. The fixed message schedule allows these purified operations to control all later actions.
For a coherent execution of $\Pi_{\mathbf r}$ on $\lambda_0$, the parties start in
\[
 \left(|\GG^\SSS|^{-1/2}\sum_{\aaV\in\GG^\SSS}\ket{\aaV,\aaV}\right)
 \otimes
 \left(|\GG^\SSS|^{-1/2}\sum_{\bbV\in\GG^\SSS}\ket{\bbV,\bbV}\right).
\]
Each party controls its operations by the first copy of its table and leaves the second copy untouched. Tracing out the second copies gives the classical input distribution $\lambda_0$, so the output probabilities agree with those of $\Pi_{\mathbf r}$ on $\lambda_0$.

For $1\le j\le r$, let $\mathbf R_j$ be the receiver's reduced state after message $j$, including the message and both copies of its table. For $\mathbf C\in\GG^\SSS$, let $\mathbf R_{j,\mathbf C}$ be this state with the sender's table fixed to $\mathbf C$ and the receiver's input still in coherent superposition. Orthogonality of the sender's second copies gives $\mathbf R_j=\E_{\mathbf C}\mathbf R_{j,\mathbf C}$. In this round, use the sender's label map $\Lab_{\bs}$, and define $\beta_j(\bs)\ge0$ by
\[
 \beta_j(\bs)^2=\E_{\bZ\sim\labdist_{\bs}}
 \Hel\!\left(\E[\mathbf R_{j,\mathbf C}\mid\Lab_{\bs}(\mathbf C)=\bZ],\mathbf R_j\right)^2.
\]

\Needspace{9\baselineskip}
The following lemma bounds the difference between the two acceptance probabilities by the sum of the per-message distances.

\begin{lemma}\label{lem:compare}
For every public random string $\mathbf r$ and every $\bs\in\II$,
\begin{equation}\label{eq:compare}
 \left|\Pr_{\lambda_{1,\bs}}[\Pi_{\mathbf r}=1]-\Pr_{\lambda_0}[\Pi_{\mathbf r}=1]\right|
 \le2\sqrt2\sum_{j=1}^r\beta_j(\bs).
\end{equation}
\end{lemma}
\proofnote We prove this lemma in \proofin{compare}{Section}{sec:aux-proofs}, following Anshu et al.~\cite[Definition~3.5 and Lemma~3.6]{ATYY17}.

To apply Lemma~\ref{lem:states}, we now bound the dimension of a common space containing all states $\mathbf R_{j,\mathbf C}$ for each fixed message $j$.

\Needspace{10\baselineskip}
\subsection{Proof of the Quantum Lower Bound}\label{sec:compare}

In this subsection, we prove Theorem~\ref{thm:quantum-lower}. A low communication cost bounds the Schmidt rank and hence the dimension needed to encode the sender's table after each message.

\begin{proof}[Proof of Theorem~\ref{thm:quantum-lower}]\proofstart{quantum-lower}
Let an unassisted quantum protocol compute $\F_n$ with cost $q$ and error at most $1/3$. Lemma~\ref{lem:dynamic-schedule} gives a protocol $\Pi$ with $r=2(q+1)$ alternating four-qubit messages and the same output distribution on every input.

Fix the public random string $\mathbf r$. The initial state is a product state, and local isometries preserve its Schmidt rank. Sending four qubits increases this rank by a factor of at most $2^4$. Thus, for each $1\le j\le r$,
\begin{equation}\label{eq:rank}
 \rank\mathbf R_j\le 2^{4j}\le 2^{4r}.
\end{equation}
For every table $\mathbf C$, the identity $\mathbf R_j=\E_{\mathbf C}\mathbf R_{j,\mathbf C}$ gives $0\preceq|\GG^\SSS|^{-1}\mathbf R_{j,\mathbf C}\preceq\mathbf R_j$. Every $\mathbf R_{j,\mathbf C}$ is therefore supported on the range of $\mathbf R_j$. By \eqref{eq:rank}, a single isometry embeds all these states in $\mathbb C^{2^{4r}}$. This isometry is independent of the table and query index.

Let $c>0$ be the constant in Lemma~\ref{lem:states}. If $4r>cm$, then $r=\Omega(m)$. Otherwise, apply the lemma to the encoding $\mathbf C\mapsto\mathbf R_{j,\mathbf C}$ in this common $2^{4r}$-dimensional space. Hellinger distance is preserved by isometries, so for every $j$,
\[
 \E_{\bs}\beta_j(\bs)\le\sqrt{\E_{\bs}\beta_j(\bs)^2}=O(1/m).
\]
Average \eqref{eq:compare} over $\mathbf r$ and a uniform query index. The acceptance probabilities from \eqref{eq:gap} then give
\[
 \tfrac13-o(1)
 \le\Pr_{\lambda_1}[\Pi=1]-\Pr_{\lambda_0}[\Pi=1]
 \le2\sqrt2\,\E_{\mathbf r}\sum_{j=1}^{r}\E_{\bs}\beta_j(\bs)
 =O(r/m).
\]
Hence $r=\Omega(m)$ in both cases. Since $q=r/2-1$ and $m=\Theta(n^{1/8-\varepsilon})$ by Lemma~\ref{lem:scale}, the desired lower bound follows.
\end{proof}

We complete the proof by establishing the two estimates used to compare the acceptance probabilities.

\subsection{Proofs of the Distribution and Comparison Lemmas}\label{sec:aux-proofs}

In this subsection, we prove Lemmas~\ref{lem:gap} and~\ref{lem:compare}. The first identifies the function values under the two input distributions. The second compares the protocol states conditioned on a common label.

\begin{proof}[Proof of Lemma~\ref{lem:gap}]\proofstart{gap}
Fix $\bs\in\II$. Lemma~\ref{lem:labels}(3) gives the marginal distribution $\labdist_{\bs}$ for Bob's modified label. Hence every table $\bbV$ satisfies
\[
 \Pr_{\lambda_{1,\bs}}[\bY=\bbV]
 =\sum_{\bZ:\,\labdist_{\bs}(\bZ)>0}\labdist_{\bs}(\bZ)
  \Pr_{\lambda_0}[\bY=\bbV\mid\Dy'_{\bs}(\bY)=\bZ]
 =|\GG^\SSS|^{-1}.
\]
The same calculation shows that $\bX$ is uniform. Under $\lambda_{1,\bs}$, query $\bs$ matches by construction. Thus $\F(\bX,\bY)=0$ exactly when $\bX\in\mathcal E$. Lemma~\ref{lem:labels}(1), averaged over $\bs$, gives the second inequality in \eqref{eq:gap}.

For the first inequality, fix $\bY=\bbV$ under $\lambda_0$. A match at $\bs$ requires
$\bX(\mathbf0)\bX(\vv_{\bs})^{-1}=\bbV_{\bs}(\mathbf0)\bbV(\vv_{\bs})^{-1}$.
Since $\vv_{\bs}\ne\mathbf0$, the left side is uniform on $\GG$. The matrices $\mathbf H(\delta)$ are distinct, so $|\GG|\ge2^{2b}$. A union bound over the $m^3$ queries proves the first inequality in \eqref{eq:gap}.
\end{proof}

\Needspace{14\baselineskip}
For the protocol comparison, fix a label. Uhlmann's theorem gives a local unitary approximating the change caused by conditioning one party's input on that label. We add these errors over the messages to compare the two parties conditioned on the same label.

\begin{proof}[Proof of Lemma~\ref{lem:compare}]\proofstart{compare}
Fix $\mathbf r$, an index $\bs\in\II$, and a label $\bZ$ with $\labdist_{\bs}(\bZ)>0$. For either party, the initial table state conditioned on this label is
\[
 \frac{1}{\sqrt{|\GG^\SSS|\labdist_{\bs}(\bZ)}}
 \sum_{\substack{\mathbf C\in\GG^\SSS\\\Lab_{\bs}(\mathbf C)=\bZ}}\ket{\mathbf C,\mathbf C}.
\]
Here $\Lab_{\bs}$ is that party's label map. Let $\ket{\psi_j}$ be the joint state of $\Pi_{\mathbf r}$ after message $j$ on the unconditioned inputs. The superscripts $\mathrm A$ and $\mathrm B$ indicate conditioning the corresponding party's input on $\bZ$. The superscript $\mathrm{AB}$ indicates conditioning both inputs independently on $\bZ$.

\proofstep{Step 1. Conditioning the sender.}
For $1\le j\le r$, let $S_j,T_j\in\{\mathrm A,\mathrm B\}$ be the sender and receiver of message $j$. Orthogonality of the sender's second table copies shows that the receiver's reduced state in $\ket{\psi_j^{S_j}}$ is $\E[\mathbf R_{j,\mathbf C}\mid\Lab_{\bs}(\mathbf C)=\bZ]$. Uhlmann's theorem~\cite[Fact~5.7]{ATYY17} gives a unitary $\mathbf U_j$ on the sender's remaining systems such that $\langle\psi_j^{S_j}|\mathbf U_j|\psi_j\rangle$ is the root fidelity of the receiver's two states. Therefore
\[
 \alpha_j=\norm{\ket{\psi_j^{S_j}}-\mathbf U_j\ket{\psi_j}}_2
 =\sqrt2\,\Hel\!\left(\E[\mathbf R_{j,\mathbf C}\mid\Lab_{\bs}(\mathbf C)=\bZ],\mathbf R_j\right)
\]
satisfies $\E_{\bZ\sim\labdist_{\bs}}\alpha_j\le\sqrt2\,\beta_j(\bs)$.

\proofstep{Step 2. Conditioning both parties.}
Apply the same unitary when the receiver's input is also conditioned on $\bZ$, and define the error
\[
 \Delta_j=\norm{\ket{\psi_j^{\mathrm{AB}}}-\mathbf U_j\ket{\psi_j^{T_j}}}_2.
\]
Before the first message, Bob's input is a separate tensor factor. Conditioning this factor preserves the distance on Alice's side, so $\Delta_1=\alpha_1$.

For $2\le j\le r$, the local isometry for message $j$ acts on $S_j=T_{j-1}$. The unitary $\mathbf U_{j-1}$ acts on the other party, $T_j=S_{j-1}$, and is extended by the identity on the new message. The two operations commute. Applying the isometry to the distances from message $j-1$ gives
\[
 \norm{\ket{\psi_j^{\mathrm{AB}}}-\mathbf U_{j-1}\ket{\psi_j^{S_j}}}_2=\Delta_{j-1},
 \qquad
 \norm{\ket{\psi_j^{T_j}}-\mathbf U_{j-1}\ket{\psi_j}}_2=\alpha_{j-1}.
\]
The unitaries $\mathbf U_{j-1}$ and $\mathbf U_j$ also commute, since they act on different parties. Insert $\mathbf U_{j-1}\ket{\psi_j^{S_j}}$ and $\mathbf U_j\mathbf U_{j-1}\ket{\psi_j}$ in the distance defining $\Delta_j$. The triangle inequality gives $\Delta_j\le\Delta_{j-1}+\alpha_j+\alpha_{j-1}$. Induction from $\Delta_1=\alpha_1$ yields
\[
 \Delta_j\le 2\sum_{i=1}^{j-1}\alpha_i+\alpha_j.
\]

Let $h=r-1$ be the penultimate message, sent by Alice. Bob receives no further information, so his output probabilities are determined by his state after message $h$. Tracing out Alice removes $\mathbf U_h$. The trace distance of pure states is at most the Euclidean distance of their state vectors, so the acceptance probabilities for $\ket{\psi_h^{\mathrm{AB}}}$ and $\ket{\psi_h^{\mathrm B}}$ differ by at most $\Delta_h$. Averaging these executions over $\bZ\sim\labdist_{\bs}$ gives the input distributions $\lambda_{1,\bs}$ and $\lambda_0$. Hence their acceptance probabilities differ by at most $2\sum_{j=1}^r\E_{\bZ\sim\labdist_{\bs}}\alpha_j\le2\sqrt2\sum_{j=1}^r\beta_j(\bs)$.
\end{proof}

The next section derives an entanglement-assisted one-way lower bound from Theorem~\ref{thm:quantum-lower} by a classical simulation.

\Needspace{22\baselineskip}
\section{One-Way Lower Bound and Interactive Upper Bound}\label{sec:matching}

In this section, we prove the one-way classical lower bound with prior entanglement and give a two-message classical upper bound without prior entanglement. Together with the bounds in Sections~\ref{sec:protocol} and~\ref{sec:lower}, these complete Theorem~\ref{thm:main}.

\subsection{Entanglement-Assisted One-Way Classical Lower Bound}\label{sec:oneway-lower}

We derive an $\Omega(\log n)$ lower bound from the interactive quantum lower bound by simulating an entanglement-assisted one-way protocol classically.

\begin{theorem}\label{thm:oneway-lower}
Every entanglement-assisted one-way classical protocol $\Pi$ for $\F_n$ with error at most $1/3$ satisfies
$\cost(\Pi)\ge(1/8-\varepsilon)\log n-O(1)$.
\end{theorem}
\proofnote We prove this theorem below.

\begin{proof}
Fix the public random string $\mathbf r$ of $\Pi$. The one-way case of Anselm et al.~\cite[Theorem~3.4]{AKLN26} gives a public-coin simultaneous-message classical protocol of total cost $O(2^{\cost(\Pi)})$. A referee uses the two messages to output a bit whose acceptance probability differs from that of $\Pi$ by at most $1/12$ on every input. Averaging over $\mathbf r$ gives error at most $5/12$.

Alice sends her simulated message to Bob. Bob computes his own simulated message and applies the referee's decision rule. Repeat independently a constant number of times and take the majority vote to reduce the error to $1/3$. Sending each bit as a computational-basis qubit gives an unassisted quantum protocol. Theorem~\ref{thm:quantum-lower} gives
\[
 \Omega(n^{1/8-\varepsilon})\le\Qcc(\F_n)\le O(2^{\cost(\Pi)}).
\]
Taking logarithms proves the theorem.
\end{proof}

Together with the one-way protocol of Theorem~\ref{thm:upper}, this gives $\Cstar(\F_n)=\Theta(\log n)$. We also obtain a tradeoff between communication and prior entanglement.

\begin{corollary}\label{cor:entanglement}
If a one-way classical protocol $\Pi$ computes $\F_n$ with error at most $1/3$ using a shared pure state of Schmidt rank $r$, then
\[
 \cost(\Pi)+\lceil\log r\rceil=\Omega(n^{1/8-\varepsilon}).
\]
\end{corollary}
\proofnote We prove this corollary below by sending Bob his share of the initial state.

\begin{proof}
Write the shared state in Schmidt form as $\sum_{i=1}^r\sqrt{p_i}\ket{a_i}\ket{b_i}$, where $p_i>0$, $\sum_i p_i=1$, and both families of vectors are orthonormal.
Alice prepares $\sum_{i=1}^r\sqrt{p_i}\ket{a_i}\ket i$ and sends the second register using $\lceil\log r\rceil$ qubits. Bob applies $\ket i\mapsto\ket{b_i}$ on the span of these basis states. The parties now share the required state and can run $\Pi$ using one qubit for each classical bit. Applying Theorem~\ref{thm:quantum-lower} to this unassisted protocol proves the bound.
\end{proof}

An EPR pair is the state $(\ket{00}+\ket{11})/\sqrt2$. A shared state of $j$ EPR pairs has Schmidt rank $2^j$. Thus an $O(\log n)$-bit protocol needs $j=\Omega(n^{1/8-\varepsilon})$ such pairs.

In the interactive model, Bob can send his point to Alice. The next protocol uses this message to identify the only possible matching query.

\Needspace{31\baselineskip}
\subsection{A Two-Message Classical Protocol}\label{sec:two-messages}

We give a two-message randomized protocol of cost $O(m)$, where $m=\Theta(n^{1/8-\varepsilon})$ is the number of bits in each coordinate of Bob's point. By \eqref{eq:incidence}, a matching query gives a line through this point. When $\aaV\notin\mathcal E$, at most one of Alice's lines contains it.

\begin{theorem}\label{thm:classical-upper}
There is a two-message classical protocol for $\F_n$ with error at most $1/4$ and communication cost at most $3m+3\log m+3$ bits.
\end{theorem}
\proofnote We prove this theorem below.

\begin{proof}
Encode a label $\bZ$ by listing its matrices in order of shift and then position. Its encoding has $2^k\cdot2bl^2|\SSS|$ bits. Using public randomness, choose two independent uniform binary strings $\mathbf r_1,\mathbf r_2$ of this length. Define
\[
 \mathsf{hash}(\bZ)
 =(\mathbf r_1\cdot\enc(\bZ),\mathbf r_2\cdot\enc(\bZ)).
\]
\begin{enumerate}
 \item Bob sends $\enc(\ppfun(\bbV))$ to Alice.
 \item If $\aaV\in\mathcal E$ or none of Alice's lines contains Bob's point, Alice sends the bit $0$. Otherwise, let $\bs$ be the unique index of a line containing the point. Alice sends
 \[
  1\Vert\enc(\bs)\Vert\mathsf{hash}(\Dy_{\bs}(\aaV)).
 \]
 \item Bob outputs $0$ if Alice's message starts with $0$. Otherwise, he reads the index $\bs$ from the next $3\log m$ bits and outputs $1$ exactly when the last two bits equal $\mathsf{hash}(\Dy'_{\bs}(\bbV))$.
\end{enumerate}
On a $1$-input, Alice sends the matching index, and Bob outputs $1$. On a $0$-input where Alice sends an index $\bs$, the labels $\bZ=\Dy_{\bs}(\aaV)$ and $\bZ'=\Dy'_{\bs}(\bbV)$ are distinct. Alice chooses $\bs$ from the inputs alone, independently of $\mathbf r_1,\mathbf r_2$. Therefore
\[
 \Pr[\mathsf{hash}(\bZ)=\mathsf{hash}(\bZ')]
 =\prod_{i=1}^2
 \Pr[\mathbf r_i\cdot(\enc(\bZ)+\enc(\bZ'))=0]
 =1/4.
\]
Bob sends $3m$ bits, and Alice sends at most $3\log m+3$ bits. This proves the error and communication bounds.
\end{proof}

A quantum protocol achieves the same cost by sending each bit in the computational basis and measuring it on receipt.

\clearpage
\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\Needspace{10\baselineskip}
\section{Input Length and Deterministic Evaluation}\label{sec:field}

In this appendix, we prove Lemma~\ref{lem:scale}. We first relate the coordinate length $m$ to the input length $n$, then give the field encodings and the evaluation algorithm.

\begin{proof}[Proof of Lemma~\ref{lem:scale}]\proofstart{scale}
\textbf{Input length.}
Recall that $m=2^{a^2k}$. Substituting the parameters in \secref{sec:parameters} gives the table length
\[
 2bl^2|\SSS|=2^{1-3a}m^{6+4/a+1/a^2}(1+3m^{1+1/a})^2
 =\Theta(m^{8+6/a+1/a^2}).
\]
The choice of $a$ gives $(8+6/a+1/a^2)(1/8-\varepsilon)\le1$. Thus both inequalities in \eqref{eq:length} hold whenever $m\le c n^{1/8-\varepsilon}$ for a sufficiently small constant $c\in(0,1]$ depending only on $a$. Increasing $k$ by one multiplies $m$ by $2^{a^2}$. The maximality of $k$ therefore gives, for all sufficiently large $n$,
\begin{equation}\label{eq:scale}
 2^{-a^2}c n^{1/8-\varepsilon}<m\le n^{1/8-\varepsilon}.
\end{equation}
We use the convention that $\lfloor n^{1/8-\varepsilon}\rfloor$ can be computed in time polynomial in $n$. Both left sides in \eqref{eq:length} increase with $k$, so integer comparisons over $O(\log n)$ candidates determine the chosen parameters.

\proofstep{Finite-field encodings.}
Both $m$ and $2b$ are powers of two. We construct the fields by successive quadratic extensions. Start with $\mathcal K_0=\mathbb F_2$ and $g_0=1$. At stage $i\ge0$, suppose $|\mathcal K_i|=2^{2^i}$ and $g_i\in\mathcal K_i$ has trace $1$ to $\mathbb F_2$. Write $\Tr_{\mathcal K_i/\mathbb F_2}$ for this field trace. For any $x\in\mathcal K_i$,
\[
 \Tr_{\mathcal K_i/\mathbb F_2}(x^2+x)
 =\sum_{j=0}^{2^i-1}(x^2+x)^{2^j}
 =x^{2^{2^i}}+x=0.
\]
Therefore $T^2+T+g_i$ has no root in $\mathcal K_i$ and is irreducible. Set
\[
 \mathcal K_{i+1}=\mathcal K_i[T]/(T^2+T+g_i),\qquad
 \theta_i=T\bmod(T^2+T+g_i),\qquad g_{i+1}=g_i\theta_i.
\]
The roots are $\theta_i$ and $\theta_i+1$, so the trace of $g_{i+1}$ from $\mathcal K_{i+1}$ to $\mathcal K_i$ is $g_i$. Transitivity of the field trace gives trace $1$ to $\mathbb F_2$. Also $|\mathcal K_{i+1}|=2^{2^{i+1}}$, completing the induction.

Take $\KK=\mathcal K_{\log m}$ and $\GF=\mathcal K_{\log(2b)}$. Every element of $\mathcal K_{i+1}$ has a unique expression $x+y\theta_i$ with $x,y\in\mathcal K_i$. Encode an element of $\mathbb F_2$ by one bit and define $\enc(x+y\theta_i)=\enc(x)\Vert\enc(y)$. At each extension, the encoding length doubles and field addition corresponds to bitwise XOR.

\proofstep{Evaluation.}
For $x,y,x',y'\in\mathcal K_i$, the relation $\theta_i^2=\theta_i+g_i$ gives
\[
 (x+y\theta_i)(x'+y'\theta_i)
 =(xx'+yy'g_i)+(xy'+yx'+yy')\theta_i.
\]
Each operation uses a constant number of operations at the preceding level. Thus construction and arithmetic take time polynomial in $b$. A nonzero element of $\mathcal K_i$ can be inverted by repeated squaring to the power $2^{2^i}-2$, using $O(2^i)$ field operations. Since $2^i\le2b$, matrix products, determinants, and inverses can all be computed in time polynomial in $n$.

Computing the differences, modifying Bob's entries, and forming all labels require $O(m^3 2^k|\SSS|)$ matrix operations. For labels $\bZ,\bZ'$ at two distinct indices of Alice, an intersection of their lines must have a common third coordinate. Hence
\[
 \lineof(\bZ)\cap\lineof(\bZ')\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists\,r\in\KK:\ r(\mathsf d(\bZ)-\mathsf d(\bZ'))
 =\mathsf h(\bZ')-\mathsf h(\bZ).
\]
Testing $\aaV\in\mathcal E$ therefore requires solving two linear equations in one unknown for each of the $\binom{m^3}{2}$ pairs. Since $2^k\le m$, all steps defining $\F_n$ take deterministic polynomial time.
\end{proof}

\Needspace{23\baselineskip}
\section{Simulation with a Fixed Message Schedule}\label{sec:dynamic-schedule}

In this appendix, we prove Lemma~\ref{lem:dynamic-schedule} by simulating each message one qubit at a time. The parties alternate, and each message contains a data qubit and three qubits encoding the status of the simulation.

\begin{proof}[Proof of Lemma~\ref{lem:dynamic-schedule}]\proofstart{dynamic-schedule}
Fix the shared random string $\mathbf r$, and suppose the original protocol sends at most $q$ qubits on every input and execution. In the simulation, Alice sends first and the parties alternate. Each message has one data qubit and a three-qubit flag in the computational basis. We use six possible flags, as follows.
\begin{enumerate}
 \item If the original protocol has stopped or the other party is due to send, send $\ket0$ with the wait flag.
 \item If the sender terminates without sending data, send $\ket0$ with the stop flag.
 \item Otherwise, prepare the original message if this is its first turn. Send the next qubit and keep the remaining qubits locally. One flag indicates that the message continues. The other three indicate that the message ends and that Alice sends next, Bob sends next, or the protocol stops.
\end{enumerate}
The receiver measures the flag and keeps the data qubit exactly in case~3. After receiving a complete original message, the receiver applies the original local operation. Conditional on the classical record, all flags are fixed. Sending the data qubits in order preserves their joint state with the remaining systems. Induction over the original messages therefore gives the same execution probabilities and the same output distribution for Bob.

Before termination, every pair of turns beginning with Alice sends at least one original data qubit or a stop notification. Thus $q+1$ pairs suffice. Pad the remaining turns with wait flags to obtain exactly $2(q+1)$ messages. The simulation uses no initial entanglement.
\end{proof}

\Needspace{14\baselineskip}
\section{The Distribution of the Query Labels}\label{sec:geometry}

In this appendix, we prove Lemma~\ref{lem:labels}. We bound the probability that two of Alice's lines intersect, prove independence of Bob's point and his original labels, and compute the distribution of his point given one modified label.

\begin{proof}[Proof of Lemma~\ref{lem:labels}]\proofstart{labels}
\textbf{Part 1. Intersecting lines.}
Let $\mathbf G$ be uniform on $\GG$. For every fixed $\delta\in\GF$, the matrix $\mathbf H(\delta)\mathbf G$ is uniform. By \eqref{eq:read}, adding $\delta$ to $\readval(\mathbf G)$ preserves its distribution. Thus $\readval(\mathbf G)$ is uniform on $\GF$. In particular, $\mathbf p=\ppfun(\bY)$ is uniform on $\KK^3$.

The shifts $\vv_{\bs}=(1,\bs)$ are distinct and nonzero. Conditional on $\bX(\mathbf0)$, the matrices $\bX(\mathbf0)\bX(\vv_{\bs})^{-1}$ are independent and uniform on $\GG$, and their joint distribution does not depend on $\bX(\mathbf0)$. Applying $\readval$ and taking the first $4m$ encoding bits gives
\begin{equation}\label{eq:random-lines}
 \bigl(\mathsf d(\Dy_{\bs}(\bX)),\mathsf h(\Dy_{\bs}(\bX))\bigr)_{\bs\in\II}
 \quad\text{is uniform on }(\KK^2\times\KK^2)^{\II}.
\end{equation}
Fix $\bs\in\II$ and a point $\mathbf t=(t_1,t_2,t_3)\in\KK^3$. The line at $\bs$ contains $\mathbf t$ exactly when its intercept is $(t_1,t_2)+t_3\mathsf d(\Dy_{\bs}(\bX))$, an event of probability $2^{-2m}$. Independence across indices and a union bound over points and pairs of indices give
\[
 \Pr[\bX\in\mathcal E]\le\binom{m^3}{2}2^{3m}(2^{-2m})^2
 =\binom{m^3}{2}2^{-m}.
\]

\proofstep{Part 2. Independence of the point and the original labels.}
Fix $\bY(\mathbf0)=\mathbf G$ and right multiply every entry of $\bY$ by $\mathbf G^{-1}$. The entry at $\mathbf0$ becomes $\Id$, and the other entries remain independent and uniform. For all $\ww,\vv\in\SSS$,
\[
 (\bY(\ww)\mathbf G^{-1})(\bY(\ww+\vv)\mathbf G^{-1})^{-1}
 =\bY(\ww)\bY(\ww+\vv)^{-1}.
\]
Thus every label is preserved, and their joint distribution is the same for every value of $\mathbf G$. Since $\mathbf p$ is determined by $\bY(\mathbf0)$,
\begin{equation}\label{eq:independent}
 \mathbf p\quad\text{is independent of}\quad(\Dy_{\bs}(\bY))_{\bs\in\II}.
\end{equation}

\proofstep{Part 3. The point given a modified label.}
Fix $\bs\in\II$. For $\delta\in\GF$, let $\mathbf H_\delta$ be the table equal to $\mathbf H(\delta)$ at $\mathbf0$ and $\Id$ elsewhere. Left multiplication of $\bbV$ by $\mathbf H_\delta$, position by position, changes its label $\bZ=\Dy_{\bs}(\bbV)$ to $\mathsf T_\delta(\bZ)$, where
\begin{equation}\label{eq:bob}
 \bigl(\mathsf T_\delta(\bZ)\bigr)_{\vv}(\ww)
 =\mathbf H_\delta(\ww)\,\bZ_{\vv}(\ww)\,\mathbf H_\delta(\ww+\vv)^{-1}
 \qquad(\vv\in\LL_{\bs},\ \ww\in\SSS).
\end{equation}
This operation permutes the tables, so $\mathsf T_\delta$ preserves the original label distribution $\labdist_{\bs}$ for every fixed $\delta$.

Write $\mathbf p=(p_1,p_2,p_3)$ and fix $r\in\KK$. Condition on $\Dy_{\bs}(\bY)=\bZ$ with $\labdist_{\bs}(\bZ)>0$ and on $p_3=r$. By \eqref{eq:independent}, $(p_1,p_2)$ remains uniform on $\KK^2$. Hence the $2m$ bits that change the intercept in \eqref{eq:modify} are uniform, and all other bits are fixed by $\bs$. The conditional distribution of $\delta_{\bs}$ is therefore independent of $\bZ$ and $r$. For every label $\bZ'$,
\[
 \Pr[\Dy'_{\bs}(\bY)=\bZ'\mid p_3=r]
 =\E_{\delta_{\bs}}\Pr_{\bZ\sim\labdist_{\bs}}
   [\mathsf T_{\delta_{\bs}}(\bZ)=\bZ']
 =\labdist_{\bs}(\bZ').
\]
Thus the modified label has distribution $\labdist_{\bs}$, and $p_3$ is uniform even after conditioning on that label. For each $\bZ$ with $\labdist_{\bs}(\bZ)>0$, \eqref{eq:incidence} gives
\begin{equation}\label{eq:line-posterior}
 \Pr[\mathbf p=(\mathsf h(\bZ)+r\mathsf d(\bZ),r)\mid\Dy'_{\bs}(\bY)=\bZ]
 =2^{-m}\qquad(r\in\KK).
 \qedhere
\end{equation}
\end{proof}

Conditioning on Bob's modified label therefore makes his point uniform on the line specified by that label.

\Needspace{13\baselineskip}
\section{Conditioning a Quantum Encoding on a Query Label}\label{sec:encoding-proof}

In this appendix, we prove the encoding bound in Lemma~\ref{lem:states}. The main estimate compares products of functions of query labels with products for independent labels. For Bob's encoding, we apply this estimate after fixing his point and then average over the point.

\subsection{Three Estimates for the Encoding Bound}\label{sec:encoding-inputs}

In this subsection, we state the three estimates used in the proof of Lemma~\ref{lem:states}. They bound encodings of labels, products of functions of the original labels, and averages of states on random lines.

Let $\mathbf x$ have any probability distribution on a finite set $\mathcal X$. For each $\bs\in\II$, let $\Lab_{\bs}:\mathcal X\to\mathcal Z_{\bs}$ be a label map to a finite set, and let $\nu_{\bs}$ be the distribution of $\Lab_{\bs}(\mathbf x)$. To average over $(\bs,\mathbf z)$, draw $\bs$ uniformly from $\II$ and then draw $\mathbf z\sim\nu_{\bs}$. For $\eta\ge0$, consider the bound
\begin{equation}\label{eq:mix}
 \left|\E_{\mathbf x}\prod_{\bs\in\mathcal J}\mathsf f_{\bs}(\Lab_{\bs}(\mathbf x))
 -\prod_{\bs\in\mathcal J}\E_{\mathbf z\sim\nu_{\bs}}\mathsf f_{\bs}(\mathbf z)\right|
 \le\eta
\end{equation}
for every $\mathcal J\subseteq\II$ of size at most $2m$ and every collection of functions $\mathsf f_{\bs}:\mathcal Z_{\bs}\to\mathbb C$ with $|\mathsf f_{\bs}|\le1$.

This product bound controls the $2m$-th moment of a matrix sum. For the next lemma, assume that \eqref{eq:mix} holds with $\eta\le\exp(-\kappa m^2)$ for a fixed constant $\kappa>0$.

\begin{lemma}\label{lem:encoding}
There is a constant $c_0>0$ such that, for every integer $0\le q\le c_0m$, every encoding $\mathbf x\mapsto\mathbf R_{\mathbf x}$ into $2^q$-dimensional density matrices satisfies
\begin{equation}\label{eq:encoding-bound}
 \E_{\bs,\mathbf z}\Hel\!\left(
 \E[\mathbf R_{\mathbf x}\mid\Lab_{\bs}(\mathbf x)=\mathbf z],\E_{\mathbf x}\mathbf R_{\mathbf x}\right)^2
 =O(m^{-2}).
\end{equation}
The constants depend only on $\kappa$.
\end{lemma}
\proofnote We prove this lemma in \proofin{encoding}{Appendix}{sec:moment}.

\Needspace{7\baselineskip}
The next lemma gives the required product bound for the original labels of a uniform table $\bX$. We use the same index sets and functions as in \eqref{eq:mix}. For each query $\bs$, right multiplication by one matrix on a coset of $\LL_{\bs}$ preserves its label $\Dy_{\bs}(\bX)$.

\begin{lemma}\label{lem:product}
There is a constant $\kappa>0$ such that, for all sufficiently large $m$ and every such product, replacing the labels $\Dy_{\bs}(\bX)$ of a uniform table $\bX$ by independent labels with the same marginals changes the expectation by at most $\exp(-\kappa m^2)$.
\end{lemma}
\proofnote We prove this lemma in \proofin{product}{Appendix}{sec:split} by averaging over right multiplication on successively smaller cosets.

For Bob's encoding, we also need to compare an average on a random line with the average over $\KK^3$. Fix an integer $q\ge0$ and a $2^q$-dimensional density matrix $\mathbf R_{\mathbf t}$ for each point $\mathbf t\in\KK^3$. Define
\[
 \mathbf R=2^{-3m}\sum_{\mathbf t\in\KK^3}\mathbf R_{\mathbf t},\qquad
 \mathbf R_{\lineof(\bZ)}=2^{-m}\sum_{r\in\KK}
 \mathbf R_{(\mathsf h(\bZ)+r\mathsf d(\bZ),r)}.
\]

\begin{lemma}\label{lem:line-average}
For every $\bs\in\II$ and every such family of states,
\[
 \E_{\bZ\sim\labdist_{\bs}}\Hel(\mathbf R_{\lineof(\bZ)},\mathbf R)^2
 \le \tfrac12\,2^{(q-m)/2}.
\]
\end{lemma}
\proofnote We prove this lemma in \proofin{line-average}{Appendix}{sec:line-average} using pairwise independence of points on a random line.

\subsection{The Encoding Bound for Alice and Bob}\label{sec:both-encodings}

In this subsection, we prove Lemma~\ref{lem:states}. Lemmas~\ref{lem:encoding} and~\ref{lem:product} directly give the bound for Alice. For Bob, we condition on his point, apply the same two lemmas, and then use Lemma~\ref{lem:line-average}.

\begin{proof}[Proof of Lemma~\ref{lem:states}]\proofstart{states}
Let $\kappa$ be the constant in Lemma~\ref{lem:product}, and let $c_0$ be the corresponding constant in Lemma~\ref{lem:encoding}. Set $c=\min\{c_0,1/2\}$ and fix an integer $0\le q\le cm$. For Alice's labels, Lemma~\ref{lem:product} gives \eqref{eq:mix} with $\nu_{\bs}=\labdist_{\bs}$. The encoding estimate \eqref{eq:encoding-bound} therefore proves \eqref{eq:states} for Alice.

\proofstep{Bob's labels at a fixed point.}
Fix an encoding $\bbV\mapsto\mathbf R_{\bbV}$ of Bob's table. The point $\mathbf p=\ppfun(\bY)$ is uniform on $\KK^3$ by Lemma~\ref{lem:labels}(2). For each $\mathbf t\in\KK^3$, let $\mathbf R_{\mathbf t}=\E[\mathbf R_{\bY}\mid\mathbf p=\mathbf t]$, and let $\mathbf R=\E_{\bY}\mathbf R_{\bY}$.

Condition on $\mathbf p=\mathbf t$. By Lemma~\ref{lem:labels}(2), this preserves the joint distribution of the original labels. For each $\bs$, the point $\mathbf t$ and original label $\bZ=\Dy_{\bs}(\bY)$ determine $\delta_{\bs}$ through \eqref{eq:modify}. The label transformation in \eqref{eq:bob} gives $\Dy'_{\bs}(\bY)=\mathsf T_{\delta_{\bs}}(\bZ)$. Fix $\mathcal J\subseteq\II$ of size at most $2m$ and functions $\mathsf f_{\bs}$ on the modified labels with $|\mathsf f_{\bs}|\le1$. Apply Lemma~\ref{lem:product} to $\bZ\mapsto\mathsf f_{\bs}(\mathsf T_{\delta_{\bs}}(\bZ))$. It gives
\[
 \left|\E\!\left[\prod_{\bs\in\mathcal J}\mathsf f_{\bs}(\Dy'_{\bs}(\bY))
       \mid\mathbf p=\mathbf t\right]
 -\prod_{\bs\in\mathcal J}\E[\mathsf f_{\bs}(\Dy'_{\bs}(\bY))
       \mid\mathbf p=\mathbf t]\right|
 \le \exp(-\kappa m^2).
\]
Hence the modified labels satisfy \eqref{eq:mix} under the conditional distribution of $\bY$ given $\mathbf p=\mathbf t$, using their conditional marginals. Apply Lemma~\ref{lem:encoding} under this distribution and average over $\mathbf p$. We obtain
\[
 \E_{\bs,\bY}\Hel\bigl(\E[\mathbf R_{\bY}\mid\mathbf p,\Dy'_{\bs}(\bY)],\mathbf R_{\mathbf p}\bigr)^2
 =O(m^{-2}).
\]

\proofstep{Averaging over the point.}
Fix $\bs\in\II$ and a modified label $\bZ$ of positive probability. Conditional on $\Dy'_{\bs}(\bY)=\bZ$, the point $\mathbf p$ is uniform on $\lineof(\bZ)$ by Lemma~\ref{lem:labels}(3). Averaging $\mathbf R_{\mathbf p}$ over this conditional distribution gives $\mathbf R_{\lineof(\bZ)}$. By convexity of squared Hellinger distance~\cite[Facts~5.4--5.5]{ATYY17}, averaging both states over the same conditional distribution cannot increase their mean squared distance. Finally, average over $\bs$ and $\bZ\sim\labdist_{\bs}$ to obtain
\begin{equation}\label{eq:condition-point}
 \E_{\bs,\bZ}\Hel\bigl(\E[\mathbf R_{\bY}\mid\Dy'_{\bs}(\bY)=\bZ],
     \mathbf R_{\lineof(\bZ)}\bigr)^2=O(m^{-2}).
\end{equation}
Since $q\le m/2$, Lemma~\ref{lem:line-average} bounds the mean squared distance from $\mathbf R_{\lineof(\bZ)}$ to $\mathbf R$ by $2^{(q-m)/2}/2=O(m^{-2})$. The triangle inequality for $\Hel$, followed by $(u+v)^2\le2u^2+2v^2$, combines this bound with \eqref{eq:condition-point} and proves \eqref{eq:states} for Bob.
\end{proof}

We prove the general encoding estimate and the random-line estimate below. \appref{sec:product} proves the product estimate for the original labels.

\subsection{A Matrix Moment Bound}\label{sec:moment}

In this subsection, we prove Lemma~\ref{lem:encoding} using a matrix moment bound. Every term in the $2m$-th moment contains at most $2m$ distinct labels, so \eqref{eq:mix} compares this moment with the moment for independent labels.

\begin{proof}[Proof of Lemma~\ref{lem:encoding}]\proofstart{encoding}
Set $c_0=\min\{1,\kappa/(4\ln 2)\}$, and fix an encoding $\mathbf x\mapsto\mathbf R_{\mathbf x}$ in dimension $2^q$ with $q\le c_0m$. For each $\bs\in\II$ and each $\mathbf z$ with $\nu_{\bs}(\mathbf z)>0$, define
\[
 \mathbf R=\E_{\mathbf x}\mathbf R_{\mathbf x},\qquad
 \mathbf R_{\bs,\mathbf z}=\E[\mathbf R_{\mathbf x}\mid\Lab_{\bs}(\mathbf x)=\mathbf z].
\]
For fixed $\bs$, write $\E_{\mathbf z}$ for expectation under $\nu_{\bs}$. Since $\E_{\mathbf z}\mathbf R_{\bs,\mathbf z}=\mathbf R$, the range of $\mathbf R$ contains the supports of every conditional state $\mathbf R_{\bs,\mathbf z}$ and every state $\mathbf R_{\mathbf x}$ of positive probability. Restrict all matrices to this range, where $\mathbf R$ is invertible.

\proofstep{Step 1. Bounding the distance by a matrix sum.}
For a fixed pair $(\bs,\mathbf z)$, define
\[
 \mathbf M=\mathbf R^{-1/2}
    (\mathbf R^{1/2}\mathbf R_{\bs,\mathbf z}\mathbf R^{1/2})^{1/2}\mathbf R^{-1/2}.
\]
Then $\mathbf M\mathbf R\mathbf M=\mathbf R_{\bs,\mathbf z}$ and
$\Tr(\mathbf R\mathbf M)=\norm{\sqrt{\mathbf R_{\bs,\mathbf z}}\sqrt{\mathbf R}}_1$.
Since $\Tr(\mathbf R\mathbf M^2)=1$,
$2\Hel(\mathbf R_{\bs,\mathbf z},\mathbf R)^2=\Tr(\mathbf R(\mathbf M-\Id)^2)$.

Define the Hermitian matrix of norm at most $1$
$\mathbf N_{\bs,\mathbf z}=(\mathbf M^2-\Id)(\mathbf M^2+\Id)^{-1}$.
For each eigenvalue $h\ge0$ of $\mathbf M$, we have
$(h-1)^2\le(h^2-1)^2/(h^2+1)$. Hence
\[
 (\mathbf M-\Id)^2\preceq
 (\mathbf M^2-\Id)\mathbf N_{\bs,\mathbf z}=(\mathbf M^2+\Id)\mathbf N_{\bs,\mathbf z}^2.
\]
The matrices $\mathbf M$ and $\mathbf N_{\bs,\mathbf z}$ commute. Multiplying by $\mathbf R$ and taking traces gives
\[
 2\Hel(\mathbf R_{\bs,\mathbf z},\mathbf R)^2
 \le \Tr((\mathbf R_{\bs,\mathbf z}-\mathbf R)\mathbf N_{\bs,\mathbf z})
 = \Tr((\mathbf R_{\bs,\mathbf z}+\mathbf R)\mathbf N_{\bs,\mathbf z}^2).
\]
The equality implies $\Tr((\mathbf R_{\bs,\mathbf z}-\mathbf R)\mathbf N_{\bs,\mathbf z})\ge\Tr(\mathbf R\mathbf N_{\bs,\mathbf z}^2)$. Adding their nonnegative difference to the upper bound yields
\[
 2\Hel(\mathbf R_{\bs,\mathbf z},\mathbf R)^2
 \le 2\Tr((\mathbf R_{\bs,\mathbf z}-\mathbf R)\mathbf N_{\bs,\mathbf z})
       -\Tr(\mathbf R\mathbf N_{\bs,\mathbf z}^2).
\]

To use the negative quadratic term in the variance bound, set
\[
 \mathbf K=\sum_{\bs\in\II}\E_{\mathbf z}\mathbf N_{\bs,\mathbf z}^2,\qquad
 \mathbf D=\mathbf K+1120m\,\Id.
\]
For each $\bs$, subtract the mean of $\mathbf N_{\bs,\mathbf z}$ and define
\[
 \mathbf V_{\bs,\mathbf z}=2\mathbf D^{-1/2}
   (\mathbf N_{\bs,\mathbf z}-\E_{\mathbf z'\sim\nu_{\bs}}\mathbf N_{\bs,\mathbf z'})
   \mathbf D^{-1/2},\qquad
 \mathbf T=\sum_{\bs\in\II}\mathbf V_{\bs,\Lab_{\bs}(\mathbf x)}.
\]
Since $\E_{\mathbf z}\Tr(\mathbf R_{\bs,\mathbf z}\mathbf N_{\bs,\mathbf z})=
\E_{\mathbf x}\Tr(\mathbf R_{\mathbf x}\mathbf N_{\bs,\Lab_{\bs}(\mathbf x)})$, summing over all $m^3$ indices gives
\[
 2m^3\,\E_{\bs,\mathbf z}\Hel(\mathbf R_{\bs,\mathbf z},\mathbf R)^2
 \le \E_{\mathbf x}\Tr\bigl(\mathbf R_{\mathbf x}
   (\mathbf D^{1/2}\mathbf T\mathbf D^{1/2}-\mathbf K)\bigr).
\]
On the event $\norm{\mathbf T}\le1$, the matrix inside the trace is at most $\mathbf D-\mathbf K=1120m\,\Id$. For every $\mathbf x$, each summand of $\mathbf D^{1/2}\mathbf T\mathbf D^{1/2}$ has norm at most $4$ and $\mathbf K\succeq0$. Splitting the expectation according to this event gives
\begin{equation}\label{eq:encoding-tail}
 \E_{\bs,\mathbf z}\Hel(\mathbf R_{\bs,\mathbf z},\mathbf R)^2
 \le 560/m^2+2\Pr[\norm{\mathbf T}>1].
\end{equation}

\proofstep{Step 2. The moment bound for independent labels.}
Draw $\mathbf z_{\bs}\sim\nu_{\bs}$ independently for all $\bs\in\II$ and set
$\mathbf T'=\sum_{\bs\in\II}\mathbf V_{\bs,\mathbf z_{\bs}}$.
Since $\mathbf D^{-1}\preceq\Id/(1120m)$, the summands are independent mean-zero Hermitian matrices of norm at most $1/(280m)$. For each $\bs$,
\[
 \E_{\mathbf z}[(\mathbf N_{\bs,\mathbf z}-\E_{\mathbf z'\sim\nu_{\bs}}\mathbf N_{\bs,\mathbf z'})^2]
 =\E_{\mathbf z}\mathbf N_{\bs,\mathbf z}^2-(\E_{\mathbf z}\mathbf N_{\bs,\mathbf z})^2
 \preceq\E_{\mathbf z}\mathbf N_{\bs,\mathbf z}^2.
\]
Use $\mathbf D^{-1}\preceq\Id/(1120m)$ for the middle factor in $\mathbf V_{\bs,\mathbf z}^2$. Summing over $\bs$ gives
\[
 \sum_{\bs\in\II}\E_{\mathbf z}\mathbf V_{\bs,\mathbf z}^2
 \preceq\frac{\mathbf D^{-1/2}\mathbf K\mathbf D^{-1/2}}{280m}
 \preceq\frac{\Id}{280m}.
\]
Tropp's matrix Bernstein inequality~\cite[Theorem~1.4]{Tropp12}, applied to $\mathbf T'$ and $-\mathbf T'$ in dimension at most $2^q$, gives the following tail bound for $y\ge1/4$.
\[
 \Pr[\norm{\mathbf T'}>y]\le 2^{q+1}\exp\!\left(-\frac{140m\,y^2}{1+y/3}\right)
 \le 2^{q+1}\exp(-32my).
\]
Integrate the tail bound against $2m\,y^{2m-1}$ for $y\ge1/4$. Since $q\le m$ and $(2m)!\le(2m)^{2m}$,
\[
 \E\Tr((\mathbf T')^{2m})\le 2^q\,\E\norm{\mathbf T'}^{2m}
 \le 2^q\,4^{-2m}+\frac{2^{2q+1}(2m)!}{(32m)^{2m}}
 \le 3\cdot 2^{-2m}.
\]

\proofstep{Step 3. The moment bound for labels of the same input.}
Fix an orthonormal basis of the range of $\mathbf R$. In the trace expansion below, $i_1,\ldots,i_{2m}$ range over this basis and $i_{2m+1}=i_1$.
\[
 \Tr(\mathbf T^{2m})
 =\sum_{\bs_1,\ldots,\bs_{2m}\in\II}\sum_{i_1,\ldots,i_{2m}}
 \prod_{j=1}^{2m}\bigl(\mathbf V_{\bs_j,\Lab_{\bs_j}(\mathbf x)}\bigr)_{i_j,i_{j+1}}.
\]
For a term with query indices $\bs_1,\ldots,\bs_{2m}$, let $\mathcal J=\{\bs_1,\ldots,\bs_{2m}\}$. For each $\bs\in\mathcal J$, collect the entries with index $\bs$ into
\[
 \mathsf f_{\bs}(\mathbf z)=\prod_{\substack{1\le j\le 2m\\\bs_j=\bs}}
    (280m\,\mathbf V_{\bs,\mathbf z})_{i_j,i_{j+1}}
 \qquad(\nu_{\bs}(\mathbf z)>0).
\]
Set $\mathsf f_{\bs}(\mathbf z)=0$ when $\nu_{\bs}(\mathbf z)=0$. The norm bound gives $|\mathsf f_{\bs}|\le1$. Since $|\mathcal J|\le2m$, the product estimate \eqref{eq:mix} bounds the change in the expected term by $\eta(280m)^{-2m}$. There are at most $(m^3\,2^q)^{2m}$ terms, and $\norm{\mathbf T}^{2m}\le\Tr(\mathbf T^{2m})$. Therefore
\[
 \Pr[\norm{\mathbf T}>1]
 \le\E\Tr(\mathbf T^{2m})
 \le \E\Tr((\mathbf T')^{2m})+\eta\left(\frac{m^2\,2^q}{280}\right)^{2m}.
\]
The choices $\eta\le\exp(-\kappa m^2)$ and $2q\ln 2\le\kappa m/2$ bound the last term by $\exp(-\kappa m^2/2+O(m\log m))$. Step~2 and \eqref{eq:encoding-tail} now prove \eqref{eq:encoding-bound}.
\end{proof}

\Needspace{11\baselineskip}
\subsection{The Average State on a Random Line}\label{sec:line-average}

In this subsection, we prove Lemma~\ref{lem:line-average}. The direction and intercept are independent and uniform, which makes the points with distinct third coordinates pairwise independent.

\begin{proof}[Proof of Lemma~\ref{lem:line-average}]\proofstart{line-average}
Fix $\bs\in\II$ and draw $\bZ\sim\labdist_{\bs}$. By \eqref{eq:random-lines}, the direction $\mathsf d(\bZ)$ and intercept $\mathsf h(\bZ)$ are independent uniform elements of $\KK^2$. Set $\mathbf a_r=\mathsf h(\bZ)+r\mathsf d(\bZ)$ for each $r\in\KK$. For distinct $r,r'$, the map from direction and intercept to $(\mathbf a_r,\mathbf a_{r'})$ has inverse
\[
 \mathsf d(\bZ)=(\mathbf a_r-\mathbf a_{r'})/(r-r'),\qquad
 \mathsf h(\bZ)=\mathbf a_r-r\mathsf d(\bZ).
\]
Thus $\mathbf a_r$ and $\mathbf a_{r'}$ are independent and uniform whenever $r\ne r'$. Let $\mathbf S_r=\E_{\bZ}\mathbf R_{(\mathbf a_r,r)}$. Uniformity gives $2^{-m}\sum_{r\in\KK}\mathbf S_r=\mathbf R$. After subtracting $\mathbf S_r$ from each term, pairwise independence makes the expected cross terms zero. Hence
\[
 \E_{\bZ}\Tr\bigl((\mathbf R_{\lineof(\bZ)}-\mathbf R)^2\bigr)
 =2^{-2m}\sum_{r\in\KK}
    \bigl(\E_{\bZ}\Tr(\mathbf R_{(\mathbf a_r,r)}^2)-\Tr(\mathbf S_r^2)\bigr)
 \le 2^{-m},
\]
since every density matrix has nonnegative eigenvalues summing to $1$. The Fuchs--van de Graaf inequality~\cite[Fact~5.3]{ATYY17}, followed by Cauchy--Schwarz in dimension $2^q$, gives
\[
 \E_{\bZ}\Hel(\mathbf R_{\lineof(\bZ)},\mathbf R)^2
 \le \tfrac12\E_{\bZ}\norm{\mathbf R_{\lineof(\bZ)}-\mathbf R}_1
 \le \tfrac12\sqrt{2^q\,\E_{\bZ}\Tr\bigl((\mathbf R_{\lineof(\bZ)}-\mathbf R)^2\bigr)}
 \le \tfrac12\,2^{(q-m)/2}.\qedhere
\]
\end{proof}

The remaining product estimate \eqref{eq:mix} is proved in \appref{sec:product}.

\Needspace{25\baselineskip}
\section{Products of Functions of Query Labels}\label{sec:product}

In this appendix, we prove Lemma~\ref{lem:product} by replacing each factor $\mathsf f_{\bs}(\Dy_{\bs}(\bX))$ by its mean. Recall that $\LL_{\bs}$ is the shift subspace for query $\bs$. Right multiplication by a common matrix on a coset of $\LL_{\bs}$ preserves the label $\Dy_{\bs}(\bX)$. We split these cosets into smaller ones and average over right multiplication on each part. \secref{sec:split} reduces the proof to the error from one split, which Sections~\ref{sec:remove} and~\ref{sec:one-factor} bound.

\subsection{Splitting Cosets}\label{sec:split}

We first define the successive splits and the averaging operators. For a polynomial $\mathbf u$ and an integer $i\ge0$, write $[T^i]\mathbf u$ for the coefficient of $T^i$. For $\bs\in\II$ and an integer $0\le r\le k$, let
\[
 \LL_{\bs,r}=\{(\mathbf u,\bs\mathbf u):\mathbf u\in\mathcal P_k,\ T^r\mid\mathbf u\}.
\]
Then $\LL_{\bs,0}=\LL_{\bs}$ and $\LL_{\bs,k}=\{\mathbf0\}$. For $r<k$, the map $(\mathbf u,\bs\mathbf u)\mapsto[T^r]\mathbf u$ maps $\LL_{\bs,r}$ onto $\mathbb F_2$ and has kernel $\LL_{\bs,r+1}$. Thus each coset $\mathcal B$ of $\LL_{\bs,r}$ is the disjoint union of the two cosets
\[
 \mathcal B_j=\{(\mathbf u,\mathbf y)\in\mathcal B:[T^r]\mathbf u=j\},\qquad j\in\{0,1\}.
\]

For a table $\bX\in\GG^\SSS$, a set $\mathcal B\subseteq\SSS$, and $\mathbf G\in\GG$, let $\bX\cdot_{\mathcal B}\mathbf G$ denote the table obtained by replacing $\bX(\ww)$ by $\bX(\ww)\mathbf G$ at each $\ww\in\mathcal B$. A function $\mathsf g:\GG^\SSS\to\mathbb C$ is invariant under right multiplication on $\mathcal B$ if $\mathsf g(\bX\cdot_{\mathcal B}\mathbf G)=\mathsf g(\bX)$ for all $\bX$ and $\mathbf G$. Define the averaging operator $\Avg_{\mathcal B}$ on these functions by
\[
 (\Avg_{\mathcal B}\mathsf g)(\bX)
 =\E_{\mathbf G\in\GG}\mathsf g(\bX\cdot_{\mathcal B}\mathbf G),
\]
where $\mathbf G$ is uniform on $\GG$. Unless stated otherwise, averages over finite sets are uniform. Since multiplication by any fixed group element preserves the uniform distribution, $\Avg_{\mathcal B}\mathsf g$ is invariant under right multiplication on $\mathcal B$ and $\Avg_{\mathcal B}^2=\Avg_{\mathcal B}$.

Fix $\mathcal J\subseteq\II$ with $|\mathcal J|\le2m$, an index $\bs\in\mathcal J$, an integer $0\le r<k$, and a coset $\mathcal B$ of $\LL_{\bs,r}$. Let $\mathsf g$ and $\mathsf g_{\bs'}$, for $\bs'\in\mathcal J\setminus\{\bs\}$, be complex-valued functions on $\GG^\SSS$ of absolute value at most $1$. The next lemma bounds the change in the expected product when the factor at $\bs$ is averaged on $\mathcal B_1$.

\begin{lemma}\label{lem:split}
Suppose $\Avg_{\mathcal B_1}\mathsf g=0$, $\mathsf g$ is invariant under right multiplication on $\mathcal B$, and each $\mathsf g_{\bs'}$ is invariant under right multiplication on every coset of $\LL_{\bs',r}$. Then
\[
 \left|\E_{\bX}\mathsf g(\bX)
 \prod_{\bs'\in\mathcal J\setminus\{\bs\}}\mathsf g_{\bs'}(\bX)\right|
 \le\exp(-\Omega(m^2)).
\]
\end{lemma}
\proofnote We prove this lemma in \proofin{split}{Appendix}{sec:remove}.

\begin{proof}[Proof of Lemma~\ref{lem:product}]\proofstart{product}
Fix a nonempty $\mathcal J$ and functions $\mathsf f_{\bs}$ as in \eqref{eq:mix}. Set $\mathsf g_{\bs}(\bX)=\mathsf f_{\bs}(\Dy_{\bs}(\bX))$ for each $\bs\in\mathcal J$. If $\vv\in\LL_{\bs}$ and $\ww\in\SSS$, then $\ww$ and $\ww+\vv$ lie in the same coset. For every $\mathbf G\in\GG$,
\[
 (\bX(\ww)\mathbf G)(\bX(\ww+\vv)\mathbf G)^{-1}
 =\bX(\ww)\bX(\ww+\vv)^{-1}.
\]
Hence $\mathsf g_{\bs}$ is invariant under right multiplication on every coset of $\LL_{\bs,0}$.

For each $r=0,\ldots,k-1$, and then each $\bs\in\mathcal J$ and coset $\mathcal B$ of $\LL_{\bs,r}$, replace $\mathsf g_{\bs}$ by $\Avg_{\mathcal B_1}\mathsf g_{\bs}$. This replacement preserves invariance on $\mathcal B$. Indeed, for any fixed $\mathbf H\in\GG$, right multiplication by $\mathbf H^{-1}$ on $\mathcal B$ and the uniformity of $\mathbf H\mathbf G\mathbf H^{-1}$ give
\[
 (\Avg_{\mathcal B_1}\mathsf g_{\bs})(\bX\cdot_{\mathcal B}\mathbf H)
 =\E_{\mathbf G}\mathsf g_{\bs}\bigl(\bX\cdot_{\mathcal B_1}
   (\mathbf H\mathbf G\mathbf H^{-1})\bigr)
 =(\Avg_{\mathcal B_1}\mathsf g_{\bs})(\bX).
\]
The new function is invariant on $\mathcal B_1$. It is also invariant on $\mathcal B_0$, since
$(\bX\cdot_{\mathcal B}\mathbf H)\cdot_{\mathcal B_1}\mathbf H^{-1}=\bX\cdot_{\mathcal B_0}\mathbf H$.
Right multiplications on disjoint cosets commute. Thus, throughout stage $r$, every factor remains invariant on all cosets of its current subspace. At the end of that stage, $\mathsf g_{\bs}$ is invariant on every coset of $\LL_{\bs,r+1}$.

At one replacement, the function $(\mathsf g_{\bs}-\Avg_{\mathcal B_1}\mathsf g_{\bs})/2$ is bounded by $1$, invariant on $\mathcal B$, and has average zero on $\mathcal B_1$. Lemma~\ref{lem:split} therefore bounds the change in the expected product by $\exp(-\Omega(m^2))$. After stage $k-1$, each factor is invariant under right multiplication at every position and is therefore constant. Averaging preserves its mean under the uniform table distribution, so this constant is $\E_{\bZ\sim\labdist_{\bs}}\mathsf f_{\bs}(\bZ)$.

For each index, the number of cosets grows from $|\SSS|/2^k$ to $|\SSS|$, and each split adds one coset. Summing the errors gives
\[
 |\mathcal J|\,|\SSS|(1-2^{-k})\exp(-\Omega(m^2))
 =\exp(-\Omega(m^2)),
\]
since $|\mathcal J|\le2m$ and $|\SSS|$ is polynomial in $m$. This proves \eqref{eq:mix}.
\end{proof}

\Needspace{19\baselineskip}
\subsection{Removing the Other Query Factors}\label{sec:remove}

\providecommand{\om}{\boldsymbol\omega}
\providecommand{\bxip}{\boldsymbol\xi}
\providecommand{\btau}{\boldsymbol\tau}

We prove Lemma~\ref{lem:split} by applying Cauchy--Schwarz once for each of $e=\log m+ak$ independent field elements. Each application removes some of the factors at indices other than $\bs$. After $e$ applications, the remaining $2^e$ factors are copies of $\mathsf g$ or its complex conjugate.

Keep $\mathcal B_0,\mathcal B_1$ and $\mathsf g$ from Lemma~\ref{lem:split}. Let $\mathcal W$ be the subspace of $\GF^l$ on the first $l-1$ coordinates, so $\GF^l=\mathcal W\oplus\GF$. Fix a basis $(\mathbf e_{\mathbf z,j})_{\mathbf z\in\mathbb F_2^e,\,1\le j\le3}$ of $\mathcal W$. For each $\om\in\mathbb F_2^e$, define $\mathbf D_{\om}$ to fix the last coordinate and map $\mathbf e_{\mathbf z,j}$ to $\mathbf e_{\mathbf z+\om,j}$. This permutation matrix has determinant $1$ in characteristic two. For each $\om$, obtain $\bX_{\om}$ by right multiplying $\bX$ at each position by a fixed matrix in $\GG$. The multipliers may depend on $\om$ and the position, but must satisfy
\begin{equation}\label{eq:table-halves}
 \bX_{\om}(\ww)=\bX(\ww)\mathbf D_{\om}^j\qquad(\ww\in\mathcal B_j,\ j\in\{0,1\}).
\end{equation}
Let $\mathsf g_{\om}=\mathsf g$ when $\om$ has even Hamming weight and $\mathsf g_{\om}=\overline{\mathsf g}$ when it has odd Hamming weight.

\begin{lemma}\label{lem:fixed-increments}
For every such basis and choice of multipliers,
\begin{equation}\label{eq:fixed-increments}
 \left|\E_{\bX}\prod_{\om\in\mathbb F_2^e}\mathsf g_{\om}(\bX_{\om})\right|
 \le\exp(-\Omega(b)).
\end{equation}
\end{lemma}
\proofnote We prove this lemma in \proofin{fixed-increments}{Appendix}{sec:one-factor}.

\begin{proof}[Proof of Lemma~\ref{lem:split}]\proofstart{split}
Let $\delta$ denote the absolute value on the left side of the claimed bound. We choose right multiplications so that each factor $\mathsf g_{\bs'}$ is independent of at least one of the $e$ field elements.

\proofstep{Separating the two halves of $\mathcal B$.}
We construct $e$ maps from $\SSS$ to $\mathbb F_2$, all equal to $j$ on $\mathcal B_j$ for $j\in\{0,1\}$. For each $\bs'\in\mathcal J\setminus\{\bs\}$, one of these maps will be constant on every coset of $\LL_{\bs',r}$.

Choose $\mathbf t_1,\ldots,\mathbf t_{3a}$ independently and uniformly from $\mathcal P_{\log m+1}$. For $\bs'=(\mathbf s'_1,\ldots,\mathbf s'_{3a})\in\mathcal J\setminus\{\bs\}$, define
\[
 \mathbf p_{\bs'}=\sum_{h=1}^{3a}\mathbf t_h(\mathbf s'_h-\mathbf s_h)\in\mathcal P_e.
\]
Every nonzero summand has degree less than $e$. Fix a component $h$ with $\mathbf s'_h\ne\mathbf s_h$. Once the other polynomials are fixed, at most one choice of $\mathbf t_h$ gives $\mathbf p_{\bs'}=0$, because $\mathbb F_2[T]$ has no zero divisors. Since $|\mathcal P_{\log m+1}|=2m$, a union bound gives probability at most $(|\mathcal J|-1)/(2m)<1$ that any $\mathbf p_{\bs'}$ vanishes. Fix a choice for which none vanishes.

Choose $\ww_0\in\mathcal B_0$. For $\ww\in\SSS$, write $\ww-\ww_0=(\mathbf u,\mathbf y)$, where $\mathbf y=(\mathbf y_1,\ldots,\mathbf y_{3a})$. For each integer $0\le i<e$, define
\begin{equation}\label{eq:form}
 \mathsf a_i(\ww)=[T^r]\mathbf u+
 [T^{r+i}]\sum_{h=1}^{3a}\mathbf t_h(\mathbf y_h-\mathbf s_h\mathbf u)\in\mathbb F_2.
\end{equation}
For $\ww\in\mathcal B_j$, we have $\mathbf y=\bs\mathbf u$ and $[T^r]\mathbf u=j$, so $\mathsf a_i(\ww)=j$. For each $\bs'\in\mathcal J\setminus\{\bs\}$, choose the least $i$ such that $[T^i]\mathbf p_{\bs'}=1$. For every $\mathbf z\in\mathcal P_k$ divisible by $T^r$,
\[
 \mathsf a_i(\ww+(\mathbf z,\bs'\mathbf z))-\mathsf a_i(\ww)
 =[T^r]\mathbf z+[T^{r+i}](\mathbf p_{\bs'}\mathbf z)
 =[T^r]\mathbf z+([T^i]\mathbf p_{\bs'})([T^r]\mathbf z)=0.
\]
Thus $\mathsf a_i$ is constant on every coset of $\LL_{\bs',r}$.

\proofstep{Right multiplication at each position.}
Identify $\mathcal W$ with $(\GF^2)^{\otimes e}\otimes\GF^3$, which has dimension $3\cdot2^e=l-1$. Index the two-dimensional factors by $0,\ldots,e-1$. For $0\le i<e$ and $\alpha\in\GF$, let $\mathbf M_i(\alpha)$ act by $\left(\begin{smallmatrix}1&\alpha\\0&1\end{smallmatrix}\right)$ on factor $i$ and fix all other factors and the last coordinate. These matrices lie in $\GG$, commute with one another, and satisfy $\mathbf M_i(\alpha)\mathbf M_i(\alpha')=\mathbf M_i(\alpha+\alpha')$. For $\boldsymbol\alpha=(\alpha_i)_{0\le i<e}\in\GF^e$, set
\[
 \mathbf R_{\boldsymbol\alpha}(\ww)=
 \prod_{i=0}^{e-1}\mathbf M_i(\alpha_i)^{\mathsf a_i(\ww)}
 \qquad(\ww\in\SSS).
\]
For the index $i$ chosen for $\bs'$, replacing $\alpha_i$ by $\alpha_i'$ right multiplies the table by $\mathbf M_i(\alpha_i'-\alpha_i)$ on the set $\{\ww:\mathsf a_i(\ww)=1\}$. This set is a union of cosets of $\LL_{\bs',r}$. Invariance on those cosets implies that $\mathsf g_{\bs'}(\bX\mathbf R_{\boldsymbol\alpha})$ is independent of $\alpha_i$.

\proofstep{Applying Cauchy--Schwarz.}
Draw $\boldsymbol\alpha$ uniformly from $\GF^e$, independently of $\bX$. For each fixed $\boldsymbol\alpha$, the table $\bX\mathbf R_{\boldsymbol\alpha}$ is uniform. Substitute it for $\bX$ in the expectation defining $\delta$, and group the factors $\mathsf g_{\bs'}$ by their chosen $i$. At step $i$, let $\mathsf f$ be the product of the factors in group $i$ and $\mathsf h$ the product of the remaining factors. Let $\mathsf h'$ be obtained by replacing $\alpha_i$ with an independent copy $\alpha_i'$, keeping the other variables fixed. Since $|\mathsf f|\le1$ and $\mathsf f$ is independent of $\alpha_i$,
\[
 |\E[\mathsf f\mathsf h]|^2\le \E\bigl[|\E_{\alpha_i}\mathsf h|^2\bigr]=\E[\mathsf h\overline{\mathsf h'}].
\]
For $j>i$, both copies of each factor in group $j$ remain independent of $\alpha_j$.

After $e$ steps, index the remaining factors by $\om=(\omega_i)_{0\le i<e}\in\mathbb F_2^e$. A bit $\omega_i=1$ selects $\alpha_i'$ instead of $\alpha_i$ and adds one conjugation. The vector $\boldsymbol\beta=(\alpha_i'-\alpha_i)_{0\le i<e}$ is uniform and independent of $\boldsymbol\alpha$. The multiplier for $\om$ is $\mathbf R_{\boldsymbol\alpha}\mathbf R_{(\omega_i\beta_i)_i}$. Substituting the uniform table $\bX\mathbf R_{\boldsymbol\alpha}$ for $\bX$ gives
\begin{equation}\label{eq:cube}
 \delta^{2^e}\le \E_{\boldsymbol\beta,\bX}\prod_{\om\in\mathbb F_2^e}
 \mathsf g_{\om}(\bX_{\om}),\qquad
 \bX_{\om}=\bX\mathbf R_{(\omega_i\beta_i)_i}.
\end{equation}

\proofstep{The remaining product.}
Fix $\boldsymbol\beta$ with no zero coordinate. In factor $i$ of $\mathcal W$, the vectors $(0,1)^{\mathsf T}$ and $(\beta_i,1)^{\mathsf T}$ form a basis that $\mathbf M_i(\beta_i)$ swaps. Use their tensor products with the standard basis of $\GF^3$ as the basis in Lemma~\ref{lem:fixed-increments}. Then
\[
 \left(\prod_{i=0}^{e-1}\mathbf M_i(\beta_i)^{\omega_i}\right)\mathbf e_{\mathbf z,j}
 =\mathbf e_{\mathbf z+\om,j}.
\]
Thus this product equals $\mathbf D_{\om}$. Since $\mathsf a_i=j$ on $\mathcal B_j$, the tables in \eqref{eq:cube} satisfy \eqref{eq:table-halves}. Lemma~\ref{lem:fixed-increments} bounds their expected product by $\exp(-\Omega(b))$ in absolute value.

A union bound gives probability at most $e\,2^{-2b}$ that $\boldsymbol\beta$ has a zero coordinate. Since the product is bounded by $1$ in absolute value, \eqref{eq:cube} yields $\delta^{2^e}\le e\,2^{-2b}+\exp(-\Omega(b))$. Taking the $2^e$-th root and using $b=m^2 2^e$ proves the lemma.
\end{proof}

\subsection{Changing One Factor}\label{sec:one-factor}

We prove Lemma~\ref{lem:fixed-increments} by changing the right multiplier in one factor. For $\bxip\in\mathbb F_2^e\setminus\{\mathbf0\}$, we first bound the effect of changing all factors with $\bxip\cdot\om=1$. A linear combination of these operations isolates one nonzero index. Averaging the factor at that index then uses $\Avg_{\mathcal B_1}\mathsf g=0$.

\begin{proof}[Proof of Lemma~\ref{lem:fixed-increments}]\proofstart{fixed-increments}
\textbf{Averaging over conjugates.}
We use a character bound in dimensions $6$ and $l$. For $d\in\{6,l\}$ and $\mathbf G\in\operatorname{SL}_d(\GF)$, let $\operatorname{supp}(\mathbf G)$ denote the codimension of its largest eigenspace over the algebraic closure. These groups are quasisimple, meaning that each equals its commutator subgroup and its quotient by the center is nonabelian simple. Indeed, their elementary generators are commutators. Every nontrivial irreducible complex representation $\mathsf U$ therefore has dimension greater than $1$. By Larsen and Tiep~\cite[Corollary~5.6]{LT24}, there is an absolute constant $\gamma>0$ such that
\[
 \frac{|\Tr(\mathsf U(\mathbf G))|}{\dim\mathsf U}
 \le 2^{-2b\gamma\operatorname{supp}(\mathbf G)}.
\]
For a uniform group element $\mathbf H$, Schur's lemma gives
$\E_{\mathbf H}\mathsf U(\mathbf H^{-1}\mathbf G\mathbf H)
=(\Tr(\mathsf U(\mathbf G))/\dim\mathsf U)\Id$.
Decomposing a unitary representation into irreducible summands gives
\begin{equation}\label{eq:conjugate}
 \left\|\E_{\mathbf H}\mathsf U(\mathbf H^{-1}\mathbf G\mathbf H)\mathbf f\right\|_2
 \le 2^{-2b\gamma\operatorname{supp}(\mathbf G)}\norm{\mathbf f}_2
\end{equation}
for every vector $\mathbf f$ orthogonal to the invariant vectors. On a function space over a finite set, we use the normalized norm $\norm{\mathsf f}_2=(\E|\mathsf f|^2)^{1/2}$ under the uniform distribution.

\proofstep{Changing a group of factors.}
Since $3\mid 2^{2b}-1$, fix an element $\zeta\in\GF$ of multiplicative order $3$. Set $\btau=\sum_{\mathbf z\in\mathbb F_2^e}\mathbf e_{\mathbf z,1}$. Every $\mathbf D_{\om}$ fixes $\btau$, hence also the line $\mathcal W_\theta$ spanned by $(\theta\btau,1)$ for each $\theta\in\GF$. The spaces $\mathcal W$ and $\mathcal W_\theta$ give a direct sum decomposition of $\GF^l$. Define $\mathbf C_\theta$ to act by $\zeta$ on $\mathcal W$ and by the identity on $\mathcal W_\theta$. In the original decomposition $\mathcal W\oplus\GF$,
\begin{equation}\label{eq:shear}
 \mathbf C_\theta=\begin{pmatrix}\zeta\Id&(1-\zeta)\theta\btau\\0&1\end{pmatrix},
 \qquad \det\mathbf C_\theta=\zeta^{3\cdot 2^e}=1.
\end{equation}
Thus $\mathbf C_\theta\in\GG$ has order $3$. Its powers with exponents in $\mathbb F_3$ are well defined by integer representatives. Fix $\theta$. For $\mathbf q=(q_{\om})_{\om\in\mathbb F_2^e}\in\mathbb F_3^{\,2^e}$, define
\[
 \mathsf c_\theta(\mathbf q)=
 \E_{\bX}\prod_{\om\in\mathbb F_2^e}
 \mathsf g_{\om}(\bX_{\om}\cdot_{\mathcal B_1}\mathbf C_\theta^{q_{\om}}).
\]
For each $\bxip\in\mathbb F_2^e$, define the vector $\mathbf b_{\bxip}\in\mathbb F_3^{\,2^e}$, indexed by $\om\in\mathbb F_2^e$, by
$(\mathbf b_{\bxip})_{\om}=\ind[\bxip\cdot\om=1]$.
The indicator takes values $0,1$, viewed as elements of $\mathbb F_3$. We claim that for every $\mathbf q$, nonzero $\bxip\in\mathbb F_2^e$, and $h\in\mathbb F_3$,
\begin{equation}\label{eq:twist}
 |\mathsf c_\theta(\mathbf q)-\mathsf c_\theta(\mathbf q+h\mathbf b_{\bxip})|
 \le 2^{1-6b\gamma}.
\end{equation}

Extend $\bxip$ to a basis of $\mathbb F_2^e$, and let $\mathbf N$ be the matrix with these basis vectors as rows and first row $\bxip$. After reindexing the basis by $\mathbf z\mapsto\mathbf N\mathbf z$, the permutation $\mathbf D_{\om}$ adds $\mathbf N\om$, whose first bit is $\bxip\cdot\om$. Combine that bit with the three-dimensional factor. For the resulting decomposition
$\GF^l=(\GF^6\otimes\GF^{\,2^{e-1}})\oplus\mathcal W_\theta$, let
\[
 \mathcal H=\{(\mathbf G\otimes\Id_{2^{e-1}})\oplus\Id_1:
              \mathbf G\in\operatorname{SL}_6(\GF)\}\subseteq\GG.
\]
Since $\zeta^6=1$, the matrix $\zeta\Id_6$ belongs to $\operatorname{SL}_6(\GF)$ and represents the central element $\mathbf C_\theta$ of $\mathcal H$. Let $\mathbf K$ swap the two values of the first bit and fix all other factors and $\mathcal W_\theta$. In dimension six, this swaps three pairs of basis vectors, so $\det\mathbf K=1$ in characteristic two. Thus $\mathbf K\in\mathcal H$. For $j=\bxip\cdot\om$, the matrix $\mathbf K^{-j}\mathbf D_{\om}$ fixes the first bit and therefore commutes with $\mathcal H$.

Draw $\mathbf G,\mathbf G'$ independently and uniformly from $\mathcal H$, independently of $\bX$. Substitute the uniform table
$(\bX\cdot_{\mathcal B_0}(\mathbf G')^{-1})\cdot_{\mathcal B_1}\mathbf G$
for $\bX$ in $\mathsf c_\theta(\mathbf q)$. In each factor, invariance on $\mathcal B$ allows right multiplication by $\mathbf G'$ on $\mathcal B$, which restores the entries on $\mathcal B_0$. The multiplier on $\mathcal B_1$ is
\[
 \mathbf G\mathbf D_{\om}\mathbf C_\theta^{q_{\om}}\mathbf G'
 =\mathbf D_{\om}\mathbf K^{-j}(\mathbf G\mathbf K^j\mathbf G')\mathbf C_\theta^{q_{\om}}.
\]
For fixed $\bX$ and $j\in\{0,1\}$, define
\[
 \mathsf t_j(\mathbf H)=
 \prod_{\om:\,\bxip\cdot\om=j}
 \mathsf g_{\om}\bigl(\bX_{\om}\cdot_{\mathcal B_1}
      (\mathbf K^{-j}\mathbf H\mathbf C_\theta^{q_{\om}})\bigr)
 \qquad(\mathbf H\in\mathcal H).
\]
Then
$\mathsf c_\theta(\mathbf q)=
\E_{\bX,\mathbf G,\mathbf G'}[\mathsf t_0(\mathbf G\mathbf G')\mathsf t_1(\mathbf G\mathbf K\mathbf G')]$.
Adding $h\mathbf b_{\bxip}$ to $\mathbf q$ replaces $\mathsf t_1(\mathbf H)$ by $\mathsf t_1(\mathbf H\mathbf C_\theta^h)$. Therefore the difference in \eqref{eq:twist} uses
$\mathsf t(\mathbf H)=\mathsf t_1(\mathbf H)-\mathsf t_1(\mathbf H\mathbf C_\theta^h)$.
This function has mean zero and $\norm{\mathsf t}_2\le2$.

The product $\mathbf G\mathbf G'$ is uniform and independent of $\mathbf G'$. Rename this product $\mathbf G$, so the argument of $\mathsf t$ becomes $\mathbf G(\mathbf G')^{-1}\mathbf K\mathbf G'$. The action $(\mathsf U(\mathbf G)\mathsf t)(\mathbf H)=\mathsf t(\mathbf H\mathbf G)$ is a unitary representation of $\mathcal H$ whose invariant functions are constant. In dimension six, $\mathbf K$ has only the eigenvalue $1$ and $\rank(\mathbf K-\Id)=3$. By Cauchy--Schwarz and \eqref{eq:conjugate}, for each fixed $\bX$,
\[
 \left|\E_{\mathbf G,\mathbf G'}\mathsf t_0(\mathbf G)
 \mathsf t(\mathbf G(\mathbf G')^{-1}\mathbf K\mathbf G')\right|
 \le \norm{\mathsf t_0}_2
 \left\|\E_{\mathbf G'}\mathsf U((\mathbf G')^{-1}\mathbf K\mathbf G')\mathsf t\right\|_2
 \le 2^{1-6b\gamma}.
\]
Averaging over $\bX$ proves \eqref{eq:twist}.

\proofstep{Isolating one factor.}
Anselm et al.~\cite[Lemma~5.7 and the proof of Theorem~5.4]{AKLN26} use a matrix of indicators for zero dot products. We use the indicators for dot product $1$ to isolate one nonzero index. Fix $\om_*\in\mathbb F_2^e\setminus\{\mathbf0\}$, and let $\mathbf q_*\in\mathbb F_3^{\,2^e}$ have a single $1$ at $\om_*$ and zeros elsewhere. Over $\mathbb F_3$,
\begin{equation}\label{eq:one}
 \mathbf q_*=-\frac{2}{2^e}\sum_{\bxip\ne\mathbf 0}
       (-1)^{\bxip\cdot\om_*}\mathbf b_{\bxip}.
\end{equation}
Indeed, $2^e$ is invertible modulo $3$. Substituting $2(\mathbf b_{\bxip})_{\om}=1-(-1)^{\bxip\cdot\om}$ gives the $\om$ coordinate of the right side as
\[
 \frac1{2^e}\sum_{\bxip\in\mathbb F_2^e}
 \bigl((-1)^{\bxip\cdot(\om_*+\om)}-(-1)^{\bxip\cdot\om_*}\bigr)
 =\ind[\om=\om_*],
\]
because a nonzero linear form on $\mathbb F_2^e$ takes both values equally often. Starting at $\mathbf0$ and adding the terms of \eqref{eq:one} one at a time, \eqref{eq:twist} gives
\begin{equation}\label{eq:one-factor}
 |\mathsf c_\theta(\mathbf0)-\mathsf c_\theta(\mathbf q_*)|
 \le (2^e-1)2^{1-6b\gamma}.
\end{equation}

\proofstep{Averaging the selected factor.}
Draw $\theta$ uniformly from $\GF$, independently of $\bX$. Only the factor at $\om_*$ in $\mathsf c_\theta(\mathbf q_*)$ depends on $\theta$. The table $\bX_{\om_*}$ is uniform and the other factors have absolute value at most $1$, so Cauchy--Schwarz gives
\[
 \bigl|\E_\theta\mathsf c_\theta(\mathbf q_*)\bigr|^2
 \le \E_{\bX}\bigl|\E_\theta\mathsf g(\bX\cdot_{\mathcal B_1}\mathbf C_\theta)\bigr|^2.
\]
Complex conjugation of $\mathsf g$ gives the same bound. Expand the square using an independent copy $\theta'$, and substitute $\bX\cdot_{\mathcal B_1}\mathbf C_\theta$ for $\bX$. By \eqref{eq:shear}, the right side becomes
\[
 \E_{\theta,\theta',\bX}\bigl[\overline{\mathsf g(\bX)}\,
 \mathsf g(\bX\cdot_{\mathcal B_1}(\mathbf C_\theta^{-1}\mathbf C_{\theta'}))\bigr],
 \qquad
 \mathbf C_\theta^{-1}\mathbf C_{\theta'}
 =\begin{pmatrix}\Id&(\zeta^{-1}-1)(\theta'-\theta)\btau\\0&1\end{pmatrix}.
\]
For $\theta\ne\theta'$, this matrix has only the eigenvalue $1$ and differs from $\Id$ by a matrix of rank $1$.

We apply \eqref{eq:conjugate} in dimension $l$. Fix $\mathbf G,\mathbf H\in\GG$. Substituting $\bX\cdot_{\mathcal B}\mathbf H^{-1}$ for $\bX$ and using invariance on $\mathcal B$ gives
\[
 \E_{\bX}\overline{\mathsf g(\bX)}\mathsf g(\bX\cdot_{\mathcal B_1}\mathbf G)
 =\E_{\bX}\overline{\mathsf g(\bX)}
 \mathsf g\bigl(\bX\cdot_{\mathcal B_1}(\mathbf H^{-1}\mathbf G\mathbf H)\bigr).
\]
For the unitary representation
$(\mathsf U(\mathbf G)\mathsf g)(\bX)=\mathsf g(\bX\cdot_{\mathcal B_1}\mathbf G)$,
the operator $\Avg_{\mathcal B_1}=\E_{\mathbf G}\mathsf U(\mathbf G)$ projects orthogonally onto the invariant functions. The assumption $\Avg_{\mathcal B_1}\mathsf g=0$ therefore makes $\mathsf g$ orthogonal to this space. For $\mathbf G=\mathbf C_\theta^{-1}\mathbf C_{\theta'}$ with $\theta\ne\theta'$, averaging the previous identity over $\mathbf H$ and applying \eqref{eq:conjugate} gives
\[
 \left|\E_{\bX}\overline{\mathsf g(\bX)}\mathsf g(\bX\cdot_{\mathcal B_1}\mathbf G)\right|
 \le \norm{\mathsf g}_2\left\|\E_{\mathbf H}\mathsf U(\mathbf H^{-1}\mathbf G\mathbf H)\mathsf g\right\|_2
 \le 2^{-2b\gamma}.
\]
Finally, $\Pr[\theta=\theta']=2^{-2b}$, and $\mathsf c_\theta(\mathbf0)$ is independent of $\theta$. Averaging \eqref{eq:one-factor} gives
\[
 |\mathsf c_\theta(\mathbf0)|
 \le (2^e-1)2^{1-6b\gamma}+\sqrt{2^{-2b}+2^{-2b\gamma}}
 \le\exp(-\Omega(b)),
\]
using $2^e=b/m^2$. This proves \eqref{eq:fixed-increments}.
\end{proof}

\Needspace{10\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{\refname}
\begingroup
\small
\bibliographystyle{plainurl}
\bibliography{references}
\endgroup

\end{document}